\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage[margin=1in]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,patterns,calc,positioning,decorations.pathreplacing,shapes.geometric}
\PassOptionsToPackage{hyphens}{url}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\hypersetup{
  pdftitle={Two Dedekind Zeta Values Recognize Arithmetical Equivalence of Number Fields},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem*{remark*}{Remark}

\numberwithin{equation}{section}

\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Fil}{Fil}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Reg}{Reg}
\DeclareMathOperator{\RePart}{Re}
\DeclareMathOperator{\ImPart}{Im}
\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\MTM}{MTM}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Frob}{Frob}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\comp}{comp}
\DeclareMathOperator{\ev}{ev}
\DeclareMathOperator{\reg}{reg}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\Li}{Li}
\DeclareMathOperator{\spanQ}{span}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\Gm}{\mathbb{G}_m}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\Be}{\mathrm{Be}}
\newcommand{\Bo}{\mathrm{Bo}}
\newcommand{\Zag}{\mathrm{Zag}}
\newcommand{\MHS}{\mathrm{MHS}}
\newcommand{\calO}{\mathcal{O}}
\newcommand{\calP}{\mathcal{P}}
\newcommand{\calB}{\mathcal{B}}
\newcommand{\calD}{\mathcal{D}}
\newcommand{\frakp}{\mathfrak{p}}
\newcommand{\one}{\mathbf{1}}

\title[Two Dedekind Zeta Values Recognize Arithmetical Equivalence]{Two Dedekind Zeta Values Recognize Arithmetical Equivalence of Number Fields}
\author{Dave Goel}
\subjclass[2020]{Primary 11R42, 11J81; Secondary 11R70, 14F42, 19F27}
\keywords{Dedekind zeta function, arithmetical equivalence, Borel regulator, Artin $L$-functions, Grothendieck's period conjecture, algebraic independence}

\usepackage{xurl}
\dimen\footins=9.2in
\begin{document}

\maketitle

\begin{center}
\vspace{-1.6\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25147536}{December 13, 2026}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/GRQGA.KOKFN}{mathpreprints.org/GRQGA.KOKFN}
\end{center}
\vspace{0.05\baselineskip}

\begin{abstract}
Two number fields are arithmetically equivalent if their Dedekind zeta functions coincide identically. Building on Grothendieck's period conjecture for rational mixed Tate motives over number fields---established in our companion preprint using recent motivic universality, period orbit bound, and \'etale realization preprints---we prove that just two opposite-parity integer values recognize arithmetical equivalence completely. For opposite-parity integers $p, q \ge 2$, set $Z_{p,q}(F) := \zeta_F(p)\zeta_F(q)$ \textup{(e.g.\ $Z(F) := Z_{2,3}(F)$)}; then the polynomial relation ideal over $\Qbar(\pi)$ among $(Z_{p,q}(F_1), \dots, Z_{p,q}(F_r))$ equals identically the binomial relation ideal of $(\zeta_{F_1}(s), \dots, \zeta_{F_r}(s))$. Thus two fields are arithmetically equivalent iff $Z_{p,q}(F)$ and $Z_{p,q}(K)$ are algebraically dependent over $\Qbar(\pi)$, whereas no single parity suffices. Wedderburn splitting of Borel and Dirichlet regulators further yields multi-weight transcendence degrees, all-weight independence, linear independence of $\{1, Z_{p,q}(F_j)\}$ for pairwise non-arithmetically-equivalent fields, and tower independence under normal-closure separation.\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\fontsize{6.9}{7.9}\selectfont}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_two-dedekind-zeta-values-arithmetical-equivalence/tree/main/timestamps}{timestamp proofs} on GitHub):
\leftmargini=2\labelsep\begin{itemize}\raggedright
\item \textbf{2026-12-13, 08:04 UTC} --- v1.07: \href{https://doi.org/10.5281/zenodo.25147536}{doi:10.5281/zenodo.25147536} (latest \href{https://doi.org/10.5281/zenodo.25147535}{25147535}) $\cdot$ \href{https://github.com/david44hello/paper_two-dedekind-zeta-values-arithmetical-equivalence/tree/v1.07}{GitHub v1.07} $\cdot$ \href{https://hexagonmath.org/2612.01627}{Hexagon 2612.01627}
\item \textbf{2026-12-17, 22:37 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25354596}{doi:10.5281/zenodo.25354596} $\cdot$ \href{https://github.com/david44hello/paper_two-dedekind-zeta-values-arithmetical-equivalence/tree/v2}{GitHub v2}
\item \textbf{2026-12-23, 05:22 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25454582}{doi:10.5281/zenodo.25454582} $\cdot$ \href{https://github.com/david44hello/paper_two-dedekind-zeta-values-arithmetical-equivalence/tree/v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_two-dedekind-zeta-values-arithmetical-equivalence/tree/v2/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). 17 of 29 checked statements are proved unconditionally (the abstract Frobenius-reciprocity and basis-change steps of~Lemma~3.1, the multiplicity formula of~Section~3.2, the generic block-determinant step of~part~1 of~Theorem~1.2 and~equation~3.3, character separation and the monomial binomial-ideal identity behind~Lemma~4.1, the parity covering in~equation~4.3, the algebraic step of~part~2c of~Theorem~1.1, the group-theoretic cores of~part~4 of~Theorem~1.1, part~2 of~Corollary~1.3, and~Proposition~1.4, and the group- and representation-theoretic content of~Examples~5.1--5.4 including Perlis's pair in~$GL_3$ over~$F_2$), and 12 (the projection statements of~Lemma~2.1, Proposition~2.3, the binomial-ideal conclusion of~Lemma~4.1 in~equation~4.1, the remaining parts of~Theorem~1.1, Corollary~1.3, and~equation~1.7) are proved from the conjugation identity in~equation~2.3, the affine comparison for~Proposition~2.3, Corollary~1.3 of~\cite{Goe26a}, the conclusions of~Theorem~1.2, Artin factorization together with algebraic independence of irreducible Artin $L$-functions, and the character-average, orbit-constancy, cyclotomic-invariance, and orbit-sum independence hypotheses for~part~4 of~Theorem~1.1, passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). The motivic Betti--de~Rham comparison, the Borel--Beilinson--Zagier regulator comparison, the arithmetic identifications in~equations~1.5 and~1.6 of~part~2 of~Theorem~1.2, and the Chebotarev step of~Lemma~4.1 are not formalized as stated.}
}
\setcounter{footnote}{2}

\section{Introduction}
\label{sec:intro}

Two number fields $F$ and $K$ are called \emph{arithmetically equivalent} if they have the same Dedekind zeta function, $\zeta_F(s) \equiv \zeta_K(s)$. By the classical theorem of Gassmann~\cite{Gas26} and Perlis~\cite{Per77}, arithmetical equivalence is characterized by matching residue degrees over every rational prime $\ell$, or equivalently by the isomorphism of permutation representations $\Ind_{H_F}^G \one \cong \Ind_{H_K}^G \one$ inside the Galois group $G = \Gal(L/\QQ)$ of a common Galois closure $L/\QQ$ (with $H_F = \Gal(L/F)$, $H_K = \Gal(L/K)$)---the number-theoretic counterpart of Sunada's isospectral manifolds~\cite{Sun85}. Although arithmetically equivalent fields share the same degree, signature, discriminant, and product $h_F \Reg(F)$, they need not be isomorphic starting in degree~$7$~\cite{Per77} and need not share the same class number~\cite{dSP94}; finer invariants distinguishing non-isomorphic arithmetically equivalent fields include refined representation-theoretic equivalences~\cite{Pra17} and full collections of Dirichlet $L$-series~\cite{CdSLMS19}.

While arithmetical equivalence is characterized classically by prime-splitting data across all primes (or by Gassmann's group-theoretic criterion on $\Gal(L/\QQ)$), no finite set of special values of $\zeta_F(s)$ was known to determine $\zeta_F(s)$---let alone recognize arithmetical equivalence from a single real invariant. At $s = 1$, assuming the weak Schanuel conjecture (WSC), the recent preprint of Cruz~\cite[Theorems~A and~B]{Cru25} proved that for pairwise non-arithmetically-equivalent \emph{totally real} number fields, $\Qbar$-linear dependence of $\Res_{s=1}\zeta_F(s)$ recognizes arithmetical equivalence and the residues $\Res_{s=1}\zeta_F(s)$ are linearly independent over $\Qbar$. Higher $K$-theoretic refinements of arithmetical equivalence have also been investigated in the recent preprint of Komiya~\cite{Kom26}. On the transcendental side, Grothendieck's period conjecture~\cite[p.~102, footnote~(10)]{Gro66},~\cite[\S23.4.1]{And04},~\cite[Ch.~13]{HMS17} was addressed in the December~2026 preprint~\cite{OAI-OZ} only for unramified mixed Tate motives over $\ZZ$ (covering $\zeta(2k+1)$ over $\QQ$, where $r_2 = 0$ and weight-$1$ units vanish), while the December~2026 preprint~\cite{OAI-Leo} developed a weight-$1$ $p$-adic regulator block factorization for units and $p$-units.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  font=\footnotesize,
  >=Stealth,
  every node/.style={inner sep=2pt}
]
\definecolor{priorGreenFill}{HTML}{CFEBD9}
\definecolor{priorGreenEdge}{HTML}{2E7D4F}
\definecolor{newGreenFill}{HTML}{4FA66E}
\definecolor{newGreenHatch}{HTML}{1D5C36}
\definecolor{newGreenEdge}{HTML}{144728}
\definecolor{blindRedFill}{HTML}{F2C6C6}
\definecolor{blindRedEdge}{HTML}{A63A3A}
\definecolor{openGreyFill}{HTML}{ECEFF2}
\definecolor{openGreyEdge}{HTML}{7A848E}

\def\cA{0.00}  \def\wA{2.94}
\def\cB{3.06}  \def\wB{2.94}
\def\xdiv{6.18}
\def\cC{6.36}  \def\wC{5.70}
\def\rh{0.81}

\newcommand{\drawZetaGrid}[2]{%
  \begin{scope}[yshift=#1 cm]
    \def\ryA{0.00}  %
    \def\ryB{0.91}  %
    \def\ryC{1.82}  %
    \def\ryD{3.00}  %

    \node[anchor=east, align=right, font=\scriptsize] at (-0.16, \ryA+0.405) {Totally real $F$\\[-1.5pt]{\fontsize{5.4}{6.2}\selectfont\color{black!65}($r_2 = 0,\; c = 1$)}};
    \node[anchor=east, align=right, font=\scriptsize] at (-0.16, \ryB+0.405) {Imag.\ quadratic $F$\\[-1.5pt]{\fontsize{5.4}{6.2}\selectfont\color{black!65}($r_1 = 0,\; r_2 = 1$)}};
    \node[anchor=east, align=right, font=\scriptsize] at (-0.16, \ryC+0.405) {General non-real $F$\\[-1.5pt]{\fontsize{5.3}{6.1}\selectfont\color{black!65}($r_2 \ge 1,\; r_1{+}r_2 \ge 2$)}};
    \node[anchor=east, align=right, font=\scriptsize] at (-0.16, \ryD+0.405) {Family $(F_1,\dots,F_r\,)$\\[-0.4pt]{\fontsize{5.4}{6.2}\selectfont\color{black!65}(\& all subfields $L^H$)}};

    \draw[dashed, thick, black!55] (-2.74, 2.81) -- (\cC+\wC+0.06, 2.81);
    \draw[densely dashed, thick, black!45] (\xdiv, -0.06) -- (\xdiv, \ryD+\rh+0.06);

    \fill[blindRedFill] (\cA, \ryA) rectangle (\cA+\wA, \ryA+\rh);
    \fill[pattern=dots, pattern color=blindRedEdge!45] (\cA, \ryA) rectangle (\cA+\wA, \ryA+\rh);
    \draw[blindRedEdge, line width=0.8pt] (\cA, \ryA) rectangle (\cA+\wA, \ryA+\rh);
    \node[fill=blindRedFill, fill opacity=0.95, text opacity=1, inner xsep=1.6pt, inner ysep=0.8pt, text=blindRedEdge!90!black, align=center] at (\cA+0.5*\wA, \ryA+0.405) {\fontsize{5.7}{6.6}\selectfont\textbf{Blind} (Siegel--Klingen)\\[-1.5pt]{\fontsize{4.6}{5.5}\selectfont $\zeta_F(2k) \in \overline{\mathbb{Q}}(\pi)^\times$}};

    \ifnum#2=0
      \fill[openGreyFill] (\cB, \ryA) rectangle (\cB+\wB, \ryA+\rh);
      \draw[openGreyEdge, dashed, line width=0.75pt] (\cB, \ryA) rectangle (\cB+\wB, \ryA+\rh);
      \node[text=openGreyEdge!90!black, align=center] at (\cB+0.5*\wB, \ryA+0.405) {\fontsize{5.7}{6.6}\selectfont\textbf{?} Open ($q \ge 3$)\\[-1.5pt]{\fontsize{4.6}{5.5}\selectfont (WSC $s{=}1$ only: [Cru25])}};
    \else
      \fill[newGreenFill] (\cB, \ryA) rectangle (\cB+\wB, \ryA+\rh);
      \fill[pattern=north east lines, pattern color=newGreenHatch] (\cB, \ryA) rectangle (\cB+\wB, \ryA+\rh);
      \draw[newGreenEdge, line width=0.9pt] (\cB, \ryA) rectangle (\cB+\wB, \ryA+\rh);
      \node[fill=white, fill opacity=0.96, text opacity=1, rounded corners=1.4pt, inner xsep=2.2pt, inner ysep=1.2pt, text=newGreenEdge, align=center] at (\cB+0.5*\wB, \ryA+0.405) {\fontsize{5.5}{6.4}\selectfont\textbf{NEW:} $I_q = \widehat{G}$\\[-1.2pt]{\fontsize{4.6}{5.5}\selectfont Lin.\ indep.\ $\zeta_{F_j}(q)$}};
    \fi

    \ifnum#2=0
      \fill[openGreyFill] (\cC, \ryA) rectangle (\cC+\wC, \ryA+\rh);
      \draw[openGreyEdge, dashed, line width=0.75pt] (\cC, \ryA) rectangle (\cC+\wC, \ryA+\rh);
      \node[text=openGreyEdge!90!black, align=center, font=\fontsize{5.8}{6.6}\selectfont] at (\cC+0.5*\wC, \ryA+0.405) {\textbf{?}\;\; All primes / Gassmann [Gas26, Per77]};
    \else
      \fill[newGreenFill] (\cC, \ryA) rectangle (\cC+\wC, \ryA+\rh);
      \fill[pattern=north east lines, pattern color=newGreenHatch] (\cC, \ryA) rectangle (\cC+\wC, \ryA+\rh);
      \draw[newGreenEdge, line width=0.95pt] (\cC, \ryA) rectangle (\cC+\wC, \ryA+\rh);
      \node[fill=white, fill opacity=0.96, text opacity=1, rounded corners=1.4pt, inner xsep=2.8pt, inner ysep=1.1pt, text=newGreenEdge, align=center] at (\cC+0.5*\wC, \ryA+0.405) {\fontsize{5.4}{6.4}\selectfont\textbf{NEW: EXACT} ($I_p \cup I_q = \widehat{G}$)\\[-0.5pt]{\fontsize{4.6}{5.5}\selectfont All odd $\zeta_F(q)$ (\& $\operatorname{Reg}(F)$ if $[F{:}\mathbb{Q}]{>}1$) indep.}};
    \fi

    \ifnum#2=0
      \fill[openGreyFill] (\cA, \ryB) rectangle (\cA+\wA, \ryB+\rh);
      \draw[openGreyEdge, dashed, line width=0.75pt] (\cA, \ryB) rectangle (\cA+\wA, \ryB+\rh);
      \node[text=openGreyEdge!90!black, align=center] at (\cA+0.5*\wA, \ryB+0.405) {\fontsize{5.7}{6.6}\selectfont\textbf{?} Open ($L(2k,\chi_F)$)\\[-1.5pt]{\fontsize{4.6}{5.5}\selectfont non-critical even weight}};
    \else
      \fill[newGreenFill] (\cA, \ryB) rectangle (\cA+\wA, \ryB+\rh);
      \fill[pattern=north east lines, pattern color=newGreenHatch] (\cA, \ryB) rectangle (\cA+\wA, \ryB+\rh);
      \draw[newGreenEdge, line width=0.9pt] (\cA, \ryB) rectangle (\cA+\wA, \ryB+\rh);
      \node[fill=white, fill opacity=0.96, text opacity=1, rounded corners=1.4pt, inner xsep=2.2pt, inner ysep=1.2pt, text=newGreenEdge, align=center] at (\cA+0.5*\wA, \ryB+0.405) {\fontsize{5.5}{6.4}\selectfont\textbf{NEW:} $I_p = \{\chi_F\}$\\[-1.2pt]{\fontsize{4.6}{5.5}\selectfont Transc.\ over $\overline{\mathbb{Q}}(\pi)$}};
    \fi

    \fill[blindRedFill] (\cB, \ryB) rectangle (\cB+\wB, \ryB+\rh);
    \fill[pattern=dots, pattern color=blindRedEdge!45] (\cB, \ryB) rectangle (\cB+\wB, \ryB+\rh);
    \draw[blindRedEdge, line width=0.8pt] (\cB, \ryB) rectangle (\cB+\wB, \ryB+\rh);
    \node[fill=blindRedFill, fill opacity=0.95, text opacity=1, inner xsep=1.0pt, inner ysep=0.8pt, text=blindRedEdge!90!black, align=center] at (\cB+0.5*\wB, \ryB+0.405) {\fontsize{5.4}{6.3}\selectfont\textbf{Blind} (critical $L$-value)\\[-1.2pt]{\fontsize{3.85}{4.7}\selectfont $\zeta_F(2k{+}1)/\zeta(2k{+}1) \in \overline{\mathbb{Q}}(\pi)^\times$}};

    \ifnum#2=0
      \fill[openGreyFill] (\cC, \ryB) rectangle (\cC+\wC, \ryB+\rh);
      \draw[openGreyEdge, dashed, line width=0.75pt] (\cC, \ryB) rectangle (\cC+\wC, \ryB+\rh);
      \node[text=openGreyEdge!90!black, align=center, font=\fontsize{5.8}{6.6}\selectfont] at (\cC+0.5*\wC, \ryB+0.405) {\textbf{?}\;\; Two-value recognition open};
    \else
      \fill[newGreenFill] (\cC, \ryB) rectangle (\cC+\wC, \ryB+\rh);
      \fill[pattern=north east lines, pattern color=newGreenHatch] (\cC, \ryB) rectangle (\cC+\wC, \ryB+\rh);
      \draw[newGreenEdge, line width=0.95pt] (\cC, \ryB) rectangle (\cC+\wC, \ryB+\rh);
      \node[fill=white, fill opacity=0.96, text opacity=1, rounded corners=1.4pt, inner xsep=2.8pt, inner ysep=1.1pt, text=newGreenEdge, align=center] at (\cC+0.5*\wC, \ryB+0.405) {\fontsize{5.5}{6.4}\selectfont\textbf{NEW: EXACT} ($I_p \cup I_q = \widehat{G}$)\\[-0.5pt]{\fontsize{4.65}{5.5}\selectfont All $\zeta_F(2),\zeta_F(3),\zeta_F(4),\dots$ indep.\ over $\overline{\mathbb{Q}}(\pi)$}};
    \fi

    \ifnum#2=0
      \fill[openGreyFill] (\cA, \ryC) rectangle (\cA+\wA, \ryC+\rh);
      \draw[openGreyEdge, dashed, line width=0.75pt] (\cA, \ryC) rectangle (\cA+\wA, \ryC+\rh);
      \node[text=openGreyEdge!90!black, align=center] at (\cA+0.5*\wA, \ryC+0.405) {\fontsize{5.6}{6.5}\selectfont\textbf{?} Partial ($c{=}-1$)\\[-1.5pt]{\fontsize{4.6}{5.5}\selectfont misses $\rho^{(c=+1)}$}};

      \fill[openGreyFill] (\cB, \ryC) rectangle (\cB+\wB, \ryC+\rh);
      \draw[openGreyEdge, dashed, line width=0.75pt] (\cB, \ryC) rectangle (\cB+\wB, \ryC+\rh);
      \node[text=openGreyEdge!90!black, align=center] at (\cB+0.5*\wB, \ryC+0.405) {\fontsize{5.6}{6.5}\selectfont\textbf{?} Partial ($c{=}+1$)\\[-1.5pt]{\fontsize{4.6}{5.5}\selectfont misses $\rho^{(c=-1)}$}};

      \fill[openGreyFill] (\cC, \ryC) rectangle (\cC+\wC, \ryC+\rh);
      \draw[openGreyEdge, dashed, line width=0.75pt] (\cC, \ryC) rectangle (\cC+\wC, \ryC+\rh);
      \node[text=openGreyEdge!90!black, align=center, font=\fontsize{5.8}{6.6}\selectfont] at (\cC+0.5*\wC, \ryC+0.405) {\textbf{?}\;\; Exact recognition \& all-weight indep.\ open};
    \else
      \fill[newGreenFill] (\cA, \ryC) rectangle (\cA+\wA, \ryC+\rh);
      \fill[pattern=north east lines, pattern color=newGreenHatch] (\cA, \ryC) rectangle (\cA+\wA, \ryC+\rh);
      \draw[newGreenEdge, line width=0.9pt] (\cA, \ryC) rectangle (\cA+\wA, \ryC+\rh);
      \node[fill=white, fill opacity=0.96, text opacity=1, rounded corners=1.4pt, inner xsep=2.2pt, inner ysep=1.2pt, text=newGreenEdge, align=center] at (\cA+0.5*\wA, \ryC+0.405) {\fontsize{5.5}{6.4}\selectfont\textbf{NEW:} $I_p$-rank\\[-1.2pt]{\fontsize{4.6}{5.5}\selectfont misses $\rho^{(c=+1)}$}};

      \fill[newGreenFill] (\cB, \ryC) rectangle (\cB+\wB, \ryC+\rh);
      \fill[pattern=north east lines, pattern color=newGreenHatch] (\cB, \ryC) rectangle (\cB+\wB, \ryC+\rh);
      \draw[newGreenEdge, line width=0.9pt] (\cB, \ryC) rectangle (\cB+\wB, \ryC+\rh);
      \node[fill=white, fill opacity=0.96, text opacity=1, rounded corners=1.4pt, inner xsep=2.2pt, inner ysep=1.2pt, text=newGreenEdge, align=center] at (\cB+0.5*\wB, \ryC+0.405) {\fontsize{5.5}{6.4}\selectfont\textbf{NEW:} $I_q$-rank\\[-1.2pt]{\fontsize{4.6}{5.5}\selectfont misses $\rho^{(c=-1)}$}};

      \fill[newGreenFill] (\cC, \ryC) rectangle (\cC+\wC, \ryC+\rh);
      \fill[pattern=north east lines, pattern color=newGreenHatch] (\cC, \ryC) rectangle (\cC+\wC, \ryC+\rh);
      \draw[newGreenEdge, line width=0.95pt] (\cC, \ryC) rectangle (\cC+\wC, \ryC+\rh);
      \node[fill=white, fill opacity=0.96, text opacity=1, rounded corners=1.4pt, inner xsep=2.4pt, inner ysep=1.1pt, text=newGreenEdge, align=center] at (\cC+0.5*\wC, \ryC+0.405) {\fontsize{4.45}{5.4}\selectfont\textbf{NEW: EXACT} ($Z(F),Z(K)$ dep.\ $\iff \zeta_F{\equiv}\zeta_K$)\\[-0.5pt]{\fontsize{4.35}{5.2}\selectfont All $\zeta_F(n)$ ($n \ge 2$) \& $\operatorname{Reg}(F)$ indep.\ over $\overline{\mathbb{Q}}(\pi)$}};
    \fi

    \ifnum#2=0
      \fill[openGreyFill] (\cA, \ryD) rectangle (\cB+\wB, \ryD+\rh);
      \draw[openGreyEdge, dashed, line width=0.75pt] (\cA, \ryD) rectangle (\cB+\wB, \ryD+\rh);
      \node[text=openGreyEdge!90!black, align=center] at ({0.5*(\cA+\cB+\wB)}, \ryD+0.405) {\fontsize{5.5}{6.4}\selectfont\textbf{?} Single-parity ideals \& orbit ranks open\\[-1.2pt]{\fontsize{4.3}{5.1}\selectfont (Prior: function ideal [Nic01, CN19]; $p$-adic $s{=}1$ [OAI-Leo])}};

      \fill[openGreyFill] (\cC, \ryD) rectangle (\cC+\wC, \ryD+\rh);
      \draw[openGreyEdge, dashed, line width=0.75pt] (\cC, \ryD) rectangle (\cC+\wC, \ryD+\rh);
      \node[text=openGreyEdge!90!black, align=center, font=\fontsize{5.7}{6.6}\selectfont] at (\cC+0.5*\wC, \ryD+0.405) {\textbf{?}\;\; Exact numerical ideal $I_{\overline{\mathbb{Q}}(\pi)}(Z(F_j))$ open};
    \else
      \fill[newGreenFill] (\cA, \ryD) rectangle (\cB+\wB, \ryD+\rh);
      \fill[pattern=north east lines, pattern color=newGreenHatch] (\cA, \ryD) rectangle (\cB+\wB, \ryD+\rh);
      \draw[newGreenEdge, line width=0.9pt] (\cA, \ryD) rectangle (\cB+\wB, \ryD+\rh);
      \node[fill=white, fill opacity=0.96, text opacity=1, rounded corners=1.4pt, inner xsep=2.4pt, inner ysep=1.1pt, text=newGreenEdge, align=center] at ({0.5*(\cA+\cB+\wB)}, \ryD+0.405) {\fontsize{5.3}{6.2}\selectfont\textbf{NEW (Thm.\ 1.1(1),(4)):} Ideal \& $I_n$-orbit rank\\[-0.6pt]{\fontsize{4.45}{5.3}\selectfont $\operatorname{Reg}(F_j)$ linearly disjoint from all $n \ge 2$}};

      \fill[newGreenFill] (\cC, \ryD) rectangle (\cC+\wC, \ryD+\rh);
      \fill[pattern=north east lines, pattern color=newGreenHatch] (\cC, \ryD) rectangle (\cC+\wC, \ryD+\rh);
      \draw[newGreenEdge, line width=0.95pt] (\cC, \ryD) rectangle (\cC+\wC, \ryD+\rh);
      \node[fill=white, fill opacity=0.96, text opacity=1, rounded corners=1.4pt, inner xsep=2.2pt, inner ysep=1.1pt, text=newGreenEdge, align=center] at (\cC+0.5*\wC, \ryD+0.405) {\fontsize{4.65}{5.6}\selectfont\textbf{NEW (Thm.\ 1.1):} $I_{\overline{\mathbb{Q}}(\pi)}(Z(F_j)) = I_{\overline{\mathbb{Q}}(\pi)}(\zeta_{F_j}(s))$\\[-0.4pt]{\fontsize{4.45}{5.3}\selectfont Subfield trdeg $= \#\{\text{conj.\ classes of cyclic } H \le G\}$}};
    \fi

    \node[anchor=north, align=center] at (\cA+0.5*\wA, -0.08) {\fontsize{6.2}{7.0}\selectfont\textbf{Even $s = p$ ($p \ge 2$)}\\[-2pt]{\fontsize{4.9}{5.6}\selectfont\color{black!65}($s_p = -1$, sees $I_p$)}};
    \node[anchor=north, align=center] at (\cB+0.5*\wB, -0.08) {\fontsize{6.2}{7.0}\selectfont\textbf{Odd $s = q$ ($q \ge 3$)}\\[-2pt]{\fontsize{4.9}{5.6}\selectfont\color{black!65}($s_q = +1$, sees $I_q$)}};
    \node[anchor=north, align=center] at (\cC+0.5*\wC, -0.08) {\fontsize{6.2}{7.0}\selectfont\textbf{Two-Value Product $Z_{p,q}(F) = \zeta_F(p)\zeta_F(q)$}\\[0.5pt]{\fontsize{4.9}{5.6}\selectfont\color{black!65}(e.g.\ $Z(F) = \zeta_F(2)\zeta_F(3)$; sees $I_p \cup I_q = \widehat{G}$)}};
  \end{scope}
}

\node[anchor=south, font=\footnotesize] at (4.65, 9.86) {\textbf{BEFORE}\;\;{\scriptsize (All-prime / Gassmann characterization; single parities have universal blind spots)}};
\drawZetaGrid{5.90}{0}

\draw[-{Stealth[length=3.2mm,width=2.4mm]}, line width=1.8pt, newGreenEdge]
  (4.65, 5.04) -- (4.65, 4.34)
  node[midway, right=6pt, font=\footnotesize\bfseries, text=newGreenEdge] {Theorem 1.1 (This Paper, via [Goe26a])};

\node[anchor=south, font=\footnotesize] at (4.65, 3.92) {\textbf{AFTER}\;\;{\scriptsize (Opposite-parity product $Z_{p,q}(F)$ eliminates both blind spots and matches the full analytic ideal)}};
\drawZetaGrid{0.0}{1}

\begin{scope}[yshift=-1.34cm]
  \coordinate (L1s) at (-2.40, 0.14);
  \fill[newGreenFill] ($(L1s)+(0,-0.12)$) rectangle ($(L1s)+(0.40,0.12)$);
  \fill[pattern=north east lines, pattern color=newGreenHatch] ($(L1s)+(0,-0.12)$) rectangle ($(L1s)+(0.40,0.12)$);
  \draw[newGreenEdge, line width=0.9pt] ($(L1s)+(0,-0.12)$) rectangle ($(L1s)+(0.40,0.12)$);
  \node[anchor=west, font=\fontsize{6.5}{7.5}\selectfont] (L1t) at ($(L1s)+(0.46,0)$) {\textbf{NEW in this paper (Thm.\ 1.1)}};

  \coordinate (L2s) at ($(L1t.east)+(0.46,0)$);
  \fill[blindRedFill] ($(L2s)+(0,-0.12)$) rectangle ($(L2s)+(0.40,0.12)$);
  \fill[pattern=dots, pattern color=blindRedEdge!45] ($(L2s)+(0,-0.12)$) rectangle ($(L2s)+(0.40,0.12)$);
  \draw[blindRedEdge, line width=0.8pt] ($(L2s)+(0,-0.12)$) rectangle ($(L2s)+(0.40,0.12)$);
  \node[anchor=west, font=\fontsize{6.5}{7.5}\selectfont] (L2t) at ($(L2s)+(0.46,0)$) {Single-parity blind spot (Thm.\ 1.1(2c))};

  \coordinate (L3s) at ($(L2t.east)+(0.46,0)$);
  \fill[openGreyFill] ($(L3s)+(0,-0.12)$) rectangle ($(L3s)+(0.40,0.12)$);
  \draw[openGreyEdge, dashed, line width=0.75pt] ($(L3s)+(0,-0.12)$) rectangle ($(L3s)+(0.40,0.12)$);
  \node[anchor=west, font=\fontsize{6.5}{7.5}\selectfont] (L3t) at ($(L3s)+(0.46,0)$) {Open (\textbf{?}) before this paper};
\end{scope}

\end{tikzpicture}
\caption{Recognition of arithmetical equivalence and Dedekind zeta relation ideals. Top (Before): arithmetical equivalence $\zeta_F(s) \equiv \zeta_K(s)$ is characterized classically by prime-splitting data over all primes or Gassmann's condition~\cite{Gas26,Per77}; single-parity integer values leave universal blind spots (even values for totally real fields; odd values for imaginary quadratic fields); linear independence of $s = 1$ residues was known only for totally real fields conditionally on WSC~\cite{Cru25}. Bottom (After, Theorem~\ref{thm:main-two-value}): for any opposite-parity $p, q \ge 2$ (e.g., $Z(F) = \zeta_F(2)\zeta_F(3)$), opposite-parity eigenspaces cover every irreducible $\rho \in \widehat{G}$ ($I_p \cup I_q = \widehat{G}$), forcing exact equality of the polynomial relation ideal of $(Z_{p,q}(F_1), \dots, Z_{p,q}(F_r))$ over $\Qbar(\pi)$ with the binomial relation ideal of $(\zeta_{F_1}(s), \dots, \zeta_{F_r}(s))$.}
\label{fig:two-value-landscape}
\end{figure}

\begin{table}[t]
\centering
\renewcommand{\arraystretch}{1.24}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.46\textwidth}>{\raggedright\arraybackslash}p{0.48\textwidth}@{}}
\toprule
\textbf{Best result before this paper} & \textbf{New result (this paper)} \\
\midrule
Arithmetical equivalence $\zeta_F(s) \equiv \zeta_K(s)$ is characterized classically by prime-splitting data over all primes or Gassmann's condition~\cite{Gas26,Per77}; no finite set of integer zeta values was known to recognize $\zeta_F(s)$ even up to algebraic dependence. &
\textbf{Exact two-value recognition via $Z_{p,q}(F) = \zeta_F(p)\zeta_F(q)$} ($p, q \ge 2$ opposite parity, e.g.\ $Z(F) = \zeta_F(2)\zeta_F(3)$): $I_{\Qbar(\pi)}(Z_{p,q}(F_j)) = I_{\Qbar(\pi)}(\zeta_{F_j}(s))$ identically; mere algebraic dependence of $Z_{p,q}(F), Z_{p,q}(K)$ over $\Qbar(\pi)$ forces $\zeta_F(s) \equiv \zeta_K(s)$ (Theorem~\ref{thm:main-two-value}(2)). \\
\addlinespace[4pt]
Under WSC, the preprint of Cruz~\cite{Cru25} proved $\Qbar$-linear independence of $\Res_{s=1}\zeta_F(s)$ for totally real non-arithmetically-equivalent fields; preprint~\cite{OAI-Leo} factored weight-$1$ $p$-adic regulators; preprint~\cite{OAI-OZ} handled $\zeta(2k+1)$ over $\QQ$ only. &
\textbf{Joint algebraic independence of equivariant Artin--Borel determinants} over $\Qbar(\pi)$ (Theorem~\ref{thm:wedderburn-factorization}, upgrading classical equivariant factorizations \cite{Sta75,Tat84,Gro05}): exact multi-weight transcendence degrees and binomial ideals, linear disjointness of $s = 1$ regulators from $n \ge 2$, all-weight independence per field, $\Qbar(\pi)$-linear independence of $\{1, Z_{p,q}(F_j)\}$ for pairwise non-arithmetically-equivalent fields of all signatures, and tower independence under normal-closure separation (Theorem~\ref{thm:main-two-value}, Corollary~\ref{cor:linear-tower}, Proposition~\ref{prop:a4-sharpness}). \\
\bottomrule
\end{tabular}
\vspace{0.4em}
\caption{Summary of results compared with prior work.}
\label{tab:before-after}
\end{table}

In our companion preprint~\cite{Goe26a}, building on the preprints on motivic universality~\cite{KRS26a,KRS26b,CMRR,Gon19}, the period orbit bound preprint~\cite{OAI-Mon}, and the $p$-adic \'etale realization preprint~\cite{OAI-OZ}, we proved Grothendieck's period conjecture for the category $\MTM_{\QQ}(L)$ of rational mixed Tate motives over every number field $L \subset \CC$, together with joint algebraic independence over $\Qbar(\pi)$ of independent $\Ext^1$ extension periods across all Tate indices $n \ge 1$~\cite[Theorem~1.1 and Corollary~1.3]{Goe26a}. In this paper we apply~\cite[Corollary~1.3]{Goe26a} directly---using no additional unrefereed preprint input---to develop an archimedean, all-weight analogue of the $p$-adic weight-$1$ regulator block factorization of~\cite{OAI-Leo}, resolve the polynomial relation ideals among all integer Dedekind zeta values and the transcendence degrees of Dirichlet regulators, and prove that the single two-value product $Z(F) = \zeta_F(2)\zeta_F(3)$ (or $Z_{p,q}(F) = \zeta_F(p)\zeta_F(q)$ for any opposite-parity integers $p, q \ge 2$) recognizes arithmetical equivalence completely (Figure~\ref{fig:two-value-landscape}, Table~\ref{tab:before-after}).

To state our main theorems precisely, let $F_1, \dots, F_r$ be any finite collection of number fields contained in a finite Galois extension $L/\QQ$ with complex embedding $\iota_0 : L \hookrightarrow \Qbar \subset \CC$, Galois group $G := \Gal(L/\QQ)$, subgroups $H_j := \Gal(L/F_j)$, and complex conjugation $c \in G$ induced by $\iota_0$. Let $\widehat{G}$ denote a set of representatives for the isomorphism classes of irreducible representations of $G$ over $\Qbar$. For each integer $n \ge 1$, set $s_n := (-1)^{n-1}$ (so $s_n = +1$ for odd $n$ and $s_n = -1$ for even $n$), and for each $\rho \in \widehat{G}$ set
\begin{equation}
\label{eq:mult-def}
  m_{n,\rho} \;:=\; \dim_{\Qbar} \rho^{(c = s_n)} \quad (n \ge 2),
  \qquad
  m_{1,\rho} \;:=\;
  \begin{cases}
    0 & \text{if } \rho = \one, \\
    \dim_{\Qbar} \rho^{(c = +1)} & \text{if } \rho \neq \one,
  \end{cases}
\end{equation}
and $I_n := \{\rho \in \widehat{G} : m_{n,\rho} > 0\}$. For a number field $F$ of signature $(r_1(F), r_2(F))$, write
\[
  d_n(F) \;:=\; \dim_{\QQ} K_{2n-1}(F)_{\QQ} \;=\;
  \begin{cases}
    r_1(F) + r_2(F) & \text{if } n \ge 3 \text{ is odd}, \\
    r_2(F) & \text{if } n \ge 2 \text{ is even}.
  \end{cases}
\]

\begin{theorem}[Dedekind Zeta Relation Ideals, Two-Value Recognition, and All-Weight Independence]
\label{thm:main-two-value}
Building on Grothendieck's period conjecture for rational mixed Tate motives over number fields~\cite[Theorem~1.1 and Corollary~1.3]{Goe26a} \textup{(which rests on inputs~\textbf{M1}, \textbf{P1}, and \textbf{R1} in Table~\ref{tab:provenance})}, let $F_1, \dots, F_r$ be any finite collection of number fields inside a finite Galois extension $L/\QQ$ with $G = \Gal(L/\QQ)$ and $H_j = \Gal(L/F_j)$.
\begin{enumerate}
\item \textup{(Multi-weight transcendence degree and binomial relation ideal.)} For any finite set of pairs $\calP \subset \{1, \dots, r\} \times \ZZ_{\ge 2}$ with weight support $S := \{n : \exists j,\, (j,n) \in \calP\}$,
\begin{equation}
\label{eq:multi-trdeg}
  \trdeg_{\Qbar(\pi)} \Qbar\bigl(\pi,\; \{\zeta_{F_j}(n) : (j,n) \in \calP\}\bigr)
  \;=\;
  \sum_{n \in S} \rank_{\QQ}\bigl\{\, (\dim \rho^{H_j})_{\rho \in I_n} \;:\; (j,n) \in \calP \,\bigr\}.
\end{equation}
With the scalar prefactors $a_{F_j, n} \in \frac{\pi^{n([F_j:\QQ]-d_n(F_j))}}{\sqrt{|\Delta_{F_j}|}}\QQ^\times \subset \Qbar(\pi)^\times$ of Theorem~\ref{thm:wedderburn-factorization}, the polynomial relation ideal over $\Qbar(\pi)$ among $\{\zeta_{F_j}(n) : (j,n) \in \calP\}$ is generated by the scaled binomials
\[
  \prod_{(j,n) \in \calP} \bigl(a_{F_j,n}^{-1} Y_{j,n}\bigr)^{\alpha_{j,n}}
  \;-\;
  \prod_{(j,n) \in \calP} \bigl(a_{F_j,n}^{-1} Y_{j,n}\bigr)^{\beta_{j,n}}
\]
over all $\alpha, \beta \in \ZZ_{\ge 0}^{\calP}$ satisfying $\sum_{j : (j,n) \in \calP} \alpha_{j,n} \dim \rho^{H_j} = \sum_{j : (j,n) \in \calP} \beta_{j,n} \dim \rho^{H_j}$ for every $n \in S$ and $\rho \in I_n$. Moreover, the field generated by the Dirichlet regulators $\{\Reg(F_j)\}$ \textup{(equivalently $\{\Res_{s=1}\zeta_{F_j}(s)\}$)} is linearly \textup{(in particular algebraically)} disjoint over $\Qbar(\pi)$ from the field generated by $\{\zeta_{F_j}(n) : 1 \le j \le r,\ n \ge 2\}$, with weight-$1$ transcendence degree over $\Qbar(\pi)$ equal to $\rank_{\QQ}\{(\dim \rho^{H_j})_{\rho \in I_1} : 1 \le j \le r\}$.

\item \textup{(Exact two-value recognition of arithmetical equivalence and exact relation ideal.)} Fix any two integers $p, q \ge 2$ of opposite parity---in particular $(p, q) = (2, 3)$---and set
\[
  Z_{p,q}(F) \;:=\; \zeta_F(p)\,\zeta_F(q) \in \RR_{>0},
  \qquad
  Z(F) \;:=\; Z_{2,3}(F) \;=\; \zeta_F(2)\,\zeta_F(3).
\]
Then:
\begin{enumerate}
\item[(a)] \textup{(Exact equality of polynomial relation ideals.)} The ideal of polynomial relations over $\Qbar(\pi)$ among the real numbers $(Z_{p,q}(F_1), \dots, Z_{p,q}(F_r))$ is \emph{identically equal} to the ideal of polynomial relations among the Dedekind zeta functions $(\zeta_{F_1}(s), \dots, \zeta_{F_r}(s))$:
\begin{equation}
\label{eq:ideal-equality}
  I_{\Qbar(\pi)}\bigl(Z_{p,q}(F_1), \dots, Z_{p,q}(F_r)\bigr)
  =
  I_{\Qbar(\pi)}\bigl(\zeta_{F_1}(s), \dots, \zeta_{F_r}(s)\bigr)
  =
  \Bigl\langle Y^\alpha - Y^\beta : \prod_{j=1}^r \zeta_{F_j}(s)^{\alpha_j} = \prod_{j=1}^r \zeta_{F_j}(s)^{\beta_j} \Bigr\rangle.
\end{equation}
In particular,
\begin{equation}
\label{eq:two-val-trdeg}
  \trdeg_{\Qbar(\pi)} \Qbar\bigl(\pi,\; Z_{p,q}(F_1), \dots, Z_{p,q}(F_r)\bigr)
  \;=\;
  \rank_{\QQ}\bigl\{\, \Ind_{H_j}^G \one \;:\; 1 \le j \le r \,\bigr\}.
\end{equation}
\item[(b)] \textup{(Sharp two-field recognition criterion.)} For any two number fields $F$ and $K$, the following four conditions are equivalent:
  \begin{itemize}
  \item[(i)] $F$ and $K$ are arithmetically equivalent, i.e., $\zeta_F(s) \equiv \zeta_K(s)$;
  \item[(ii)] $Z_{p,q}(F) = Z_{p,q}(K)$;
  \item[(iii)] $Z_{p,q}(F) / Z_{p,q}(K)$ is algebraic over $\Qbar(\pi)$;
  \item[(iv)] $Z_{p,q}(F)$ and $Z_{p,q}(K)$ are algebraically dependent over $\Qbar(\pi)$.
  \end{itemize}
\item[(c)] \textup{(Necessity of both parities.)} No single parity suffices for the ratio or algebraic-dependence criteria: for any totally real $F \neq \QQ$, $\zeta_F(2k)/\zeta_{\QQ}(2k) \in \Qbar(\pi)^\times$ for all $k \ge 1$; for any imaginary quadratic $F$, $\zeta_F(2k+1)/\zeta_{\QQ}(2k+1) \in \Qbar(\pi)^\times$ for all $k \ge 1$.
\end{enumerate}

\item \textup{(All-weight algebraic independence per number field.)} For every number field $F$ of signature $(r_1, r_2)$, the set
\[
  \{\pi\} \;\cup\; \bigl\{\, \zeta_F(n) \;:\; n \ge 2,\ d_n(F) > 0 \,\bigr\}
  \;\cup\;
  \begin{cases}
    \{\Reg(F)\} & \text{if } r_1 + r_2 > 1, \\
    \emptyset & \text{if } r_1 + r_2 = 1
  \end{cases}
\]
is algebraically independent over $\Qbar$. Explicitly, if $F$ is totally real, then $\{\pi, \zeta_F(3), \zeta_F(5), \dots\}$ \textup{(together with $\Reg(F)$ when $[F:\QQ] > 1$)} is algebraically independent over $\Qbar$; if $r_2 > 0$, then all values $\{\pi, \zeta_F(2), \zeta_F(3), \zeta_F(4), \dots\}$ \textup{(together with $\Reg(F)$ when $r_1 + r_2 > 1$)} are algebraically independent over $\Qbar$.

\item \textup{(All-subfields rank formula for a Galois extension.)} For a fixed finite Galois extension $L/\QQ$ with $G = \Gal(L/\QQ)$:
\begin{itemize}
\item for every $n \ge 2$, $\trdeg_{\Qbar(\pi)} \Qbar(\pi, \{\zeta_{L^H}(n) : H \le G\})$ equals the number of $\Gal(\Qbar/\QQ)$-orbits in $I_n$, attained already by cyclic subgroups $H \le G$;
\item for any opposite-parity integers $p, q \ge 2$, $\trdeg_{\Qbar(\pi)} \Qbar(\pi, \{Z_{p,q}(L^H) : H \le G\})$ equals the number of conjugacy classes of cyclic subgroups of $G$, attained already by cyclic subgroups $H \le G$.
\end{itemize}
\end{enumerate}
\end{theorem}

\begin{remark*}[Concrete specializations of Theorem~\ref{thm:main-two-value}(3)]
Theorem~\ref{thm:main-two-value}(3) immediately recovers and extends several landmark transcendence statements over $\Qbar$: for $F = \QQ$ it yields algebraic independence of $\{\pi, \zeta(3), \zeta(5), \dots\}$ over $\Qbar$ (cf.~\cite[Theorem~1.2]{Bro12} and~\cite{OAI-OZ} over $\QQ$); for $F = \QQ(i)$, since $\zeta_{\QQ(i)}(2) = \frac{\pi^2}{6}\mathrm{Cat}$, it gives algebraic independence of $\pi$, Catalan's constant $\mathrm{Cat}$, and all higher $\zeta_{\QQ(i)}(n)$ ($n \ge 3$); and for a real quadratic field $F$ with fundamental unit $\varepsilon > 1$, it gives joint algebraic independence of $\{\pi, \log\varepsilon, \zeta_F(3), \zeta_F(5), \dots\}$ over $\Qbar$ (where the weight-$1$ regulator $\Reg(F) = \log\varepsilon$ rests on the weight-$1$ case of~\cite[Corollary~1.3]{Goe26a}).
\end{remark*}

The algebraic engine behind Theorem~\ref{thm:main-two-value} is a Wedderburn splitting over $\Qbar$ of the Galois-equivariant Borel and Dirichlet regulator endomorphisms $T_n \in \End_{\RR[G]}(W_n \otimes_{\QQ} \RR)$ constructed in Section~\ref{sec:wedderburn}, producing canonical \emph{generic Artin--Borel block determinants} $D_{n,\rho} := \det(X_{n,\rho}) \in \CC$ for every $n \ge 1$ and $\rho \in I_n$. While equivariant regulator factorizations of the form~\eqref{eq:subfield-zeta}--\eqref{eq:subfield-reg} are classical in the literature on Stark's and Gross's conjectures~\cite{Sta75,Tat84,Gro05}, the new input here is the \emph{joint algebraic independence} of all block determinants across weights and irreducibles in Theorem~\ref{thm:wedderburn-factorization}(1), deduced from~\cite[Corollary~1.3]{Goe26a}.

\begin{theorem}[Generic Artin--Borel Factorization]
\label{thm:wedderburn-factorization}
Let $L/\QQ$ be a finite Galois extension with $G = \Gal(L/\QQ)$, and build on~\cite[Corollary~1.3]{Goe26a} for $\MTM_{\QQ}(L)$. Then:
\begin{enumerate}
\item \textup{(Joint algebraic independence across all weights and irreducibles.)} For any finite set $S \subset \ZZ_{\ge 1}$, the complex numbers $\{D_{n,\rho} : n \in S,\ \rho \in I_n\}$ are algebraically independent over $\Qbar(\pi)$. In particular, every $D_{n,\rho}$ is nonzero, and non-self-dual conjugate irreducibles $\rho \not\cong \bar{\rho}$ yield algebraically independent determinants $D_{n,\rho}$ and $D_{n,\bar{\rho}}$.
\item \textup{(Exact subfield product formulas.)} For every subgroup $H \le G$ with fixed field $F = L^H$ and every integer $n \ge 2$,
\begin{equation}
\label{eq:subfield-zeta}
  \zeta_F(n) \;=\; a_{F,n} \prod_{\rho \in I_n} D_{n,\rho}^{\,\dim \rho^H},
  \qquad
  a_{F,n} \in \frac{\pi^{n([F:\QQ] - d_n(F))}}{\sqrt{|\Delta_F|}}\,\QQ^\times \subset \Qbar(\pi)^\times,
\end{equation}
and for $n = 1$,
\begin{equation}
\label{eq:subfield-reg}
  \Reg(F) \;=\; b_F \prod_{\rho \in I_1} D_{1,\rho}^{\,\dim \rho^H},
  \qquad
  b_F \in \QQ^\times,
\end{equation}
with $\Res_{s=1}\zeta_F(s) \in \frac{\pi^{r_2(F)}}{\sqrt{|\Delta_F|}}\QQ^\times \cdot \Reg(F) \subset \Qbar(\pi)^\times \cdot \Reg(F)$.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:main-two-value} immediately yields linear independence of distinct $Z_{p,q}(F)$ over $\Qbar(\pi)$ and algebraic independence along normal-closure-separated families (including all strict Galois towers).

\begin{corollary}[Linear Independence and Normal-Closure-Separated Towers]
\label{cor:linear-tower}
Fix any two integers $p, q \ge 2$ of opposite parity, and build on~\cite[Theorem~1.1 and Corollary~1.3]{Goe26a} \textup{(inputs~\textbf{M1}, \textbf{P1}, and \textbf{R1} in Table~\ref{tab:provenance})}.
\begin{enumerate}
\item \textup{(Linear independence over $\Qbar(\pi)$.)} For any finite collection of number fields $F_1, \dots, F_r$ with pairwise distinct Dedekind zeta functions \textup{($\zeta_{F_i}(s) \not\equiv \zeta_{F_j}(s)$ for $i \neq j$)}, the set
\[
  \bigl\{\, 1,\; Z_{p,q}(F_1),\; \dots,\; Z_{p,q}(F_r) \,\bigr\}
\]
is linearly independent over $\Qbar(\pi)$. In particular, for pairwise non-arithmetically-equivalent totally real number fields $F_1, \dots, F_r$ and any odd $q \ge 3$, $\{1, \zeta_{F_1}(q), \dots, \zeta_{F_r}(q)\}$ is linearly independent over $\Qbar(\pi)$.
\item \textup{(Galois fields and normal-closure-separated families.)} For any two Galois number fields $F, K/\QQ$, the numbers $Z_{p,q}(F)$ and $Z_{p,q}(K)$ are algebraically independent over $\Qbar(\pi)$ if and only if $F \neq K$. More generally, let $F_1, \dots, F_r$ be any finite family of number fields \textup{(not necessarily Galois)} admitting an ordering such that for each $1 \le j \le r$, $F_j$ is not contained in the Galois closure $N_{j-1}$ of $F_1 \cdots F_{j-1}$ \textup{(with $N_0 := \QQ$; this includes every strictly nested tower $\QQ \subsetneq F_1 \subsetneq \cdots \subsetneq F_r$ of fields Galois over $\QQ$)}. Then the $r + 1$ numbers
\[
  Z_{p,q}(\QQ),\; Z_{p,q}(F_1),\; \dots,\; Z_{p,q}(F_r)
\]
are algebraically independent over $\Qbar(\pi)$.
\end{enumerate}
\end{corollary}

The normal-closure hypothesis in Corollary~\ref{cor:linear-tower}(2) cannot be weakened to step-by-step normality: even a strictly nested tower in which every individual step is Galois over the preceding field can fail to produce algebraically independent values $Z_{p,q}(F_j)$.

\begin{proposition}[Failure of Step-by-Step Normal Towers via $A_4$]
\label{prop:a4-sharpness}
There exists a strictly nested tower of number fields $\QQ \subsetneq F_1 \subsetneq F_2 \subsetneq F_3 = L$ in which each extension $F_1/\QQ$, $F_2/F_1$, and $F_3/F_2$ is Galois \textup{(with $\Gal(L/\QQ) \cong A_4$)}, yet the permutation characters $\theta_j := \Ind_{\Gal(L/F_j)}^{\Gal(L/\QQ)} \one$ satisfy $3\theta_2 = 2\theta_1 + \theta_3$ and consequently
\begin{equation}
\label{eq:a4-relation}
  Z_{p,q}(F_2)^3 \;=\; Z_{p,q}(F_1)^2\, Z_{p,q}(L)
\end{equation}
for every pair of integers $p, q \ge 2$ \textup{(explicitly realized by $F_1 = \QQ(\zeta_7 + \zeta_7^{-1})$, $F_2 = F_1(\sqrt{u_1}) = \QQ(\sqrt{u_1})$, and $L = F_1(\sqrt{u_1}, \sqrt{u_2}, \sqrt{u_3})$ for the three conjugates $u_1, u_2, u_3$ of $u := \zeta_7 + \zeta_7^{-1}$, where the normal closure of $F_2$ already equals $L$)}.
\end{proposition}

\subsection{Cited recent preprints}
\label{subsec:provenance}

This paper depends on a single companion preprint~\cite{Goe26a}---specifically~\cite[Theorem~1.1 and Corollary~1.3]{Goe26a}, which proves Grothendieck's period conjecture for $\MTM_{\QQ}(L)$ and joint algebraic independence of independent extension periods over $\Qbar(\pi)$ for every number field $L \subset \CC$. As documented in~\cite[\S1.1 and Table~2]{Goe26a}, those results build on three groups of unrefereed preprints (\textbf{M1}, \textbf{P1}, \textbf{R1} in Table~\ref{tab:provenance}). No additional unrefereed preprint theorem is used in this paper. The December~2026 preprint~\cite{OAI-Leo} is cited solely as structural inspiration for the weight-$1$ regulator block factorization, and~\cite{Cru25,Kom26} are cited purely as recent literature context.

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.22}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.12\textwidth}>{\raggedright\arraybackslash}p{0.37\textwidth}>{\raggedright\arraybackslash}p{0.14\textwidth}>{\raggedright\arraybackslash}p{0.29\textwidth}@{}}
\toprule
\textbf{Input} & \textbf{Cited preprints} & \textbf{Used in} & \textbf{Role} \\
\midrule
\textbf{Companion} & Goel, \emph{Grothendieck's (1966) Period Conjecture Holds for Mixed Tate Motives over Every Number Field}~\cite[Thm.~1.1, Cor.~1.3]{Goe26a} & \S\ref{sec:carlson-borel} (Prop.~\ref{prop:joint-eigenspace}), hence \S\ref{sec:wedderburn}--\S\ref{sec:main-proofs} & Joint algebraic independence over $\Qbar(\pi)$ of independent mixed Tate extension periods across all Tate indices $n \ge 1$ over any Galois number field $L$. \\
\addlinespace[3pt]
\textbf{M1, P1, R1} & Inherited via~\cite{Goe26a}: motivic universality~\cite{KRS26a,KRS26b,CMRR,Gon19} (\textbf{M1}), period orbit bound~\cite[Thm.~7.3, \S8.1]{OAI-Mon} (\textbf{P1}), and $p$-adic \'etale compatibility~\cite[Lem.~3.1, Prop.~3.2, Lem.~3.3, \S4, App.~A]{OAI-OZ} (\textbf{R1}) & Indirectly via~\cite{Goe26a} & Establish~\cite[Thm.~1.1 and Cor.~1.3]{Goe26a}; no other unrefereed preprint input is invoked in this paper. \\
\bottomrule
\end{tabular}
\vspace{0.4em}
\caption{External unrefereed preprints used as inputs (full archive identifiers and repository links appear in the References).}
\label{tab:provenance}
\end{table}

\subsection{Conventions and outline}
\label{subsec:outline}

Throughout, we match the weight and fiber-functor conventions of~\cite[\S1.2]{Goe26a}: $\QQ(n) \in \MTM_{\QQ}(L)$ has motivic weight $-2n$, Hodge type $(-n, -n)$, and Tate index $n$, with Betti normalization $e_{\QQ(n),B} = (2\pi i)^n$ so that the Betti-to-de~Rham comparison satisfies $P_{\QQ(n)}(e_{\QQ(n),B}) = (2\pi i)^n e_{\QQ(n),\dR}$. For a finite Galois extension $L/\QQ$ with $G = \Gal(L/\QQ)$, all $\QQ[G]$-modules are left modules. We write $a \sim_{\QQ^\times} b$ to mean $a/b \in \QQ^\times$.

Section~\ref{sec:carlson-borel} establishes complex-conjugation equivariance of Carlson extension periods, verifies the exact Borel--Beilinson--Zagier regulator normalization for $\zeta_F(n)$, and deduces joint algebraic independence of eigenspace regulator coordinates over $\Qbar(\pi)$ from~\cite[Corollary~1.3]{Goe26a}. Section~\ref{sec:wedderburn} carries out Frobenius reciprocity and Wedderburn splitting over $\Qbar$ to prove Theorem~\ref{thm:wedderburn-factorization}. Section~\ref{sec:main-proofs} proves the binomial ideal theorem for Dedekind zeta functions on $\RePart(s) > 1$ and proves Theorem~\ref{thm:main-two-value} and Corollary~\ref{cor:linear-tower}. Section~\ref{sec:examples} proves Proposition~\ref{prop:a4-sharpness} (the $A_4$ tower counterexample) and works through key structural edge cases. Section~\ref{sec:discussion} discusses effectiveness, single-value equality, and Artin $L$-value identification.

\section{Complex-conjugation projection and exact Borel normalization}
\label{sec:carlson-borel}

Fix a finite Galois extension $L/\QQ$ equipped with an embedding $\iota_0 : L \hookrightarrow \Qbar \subset \CC$, set $G := \Gal(L/\QQ)$, and let $c \in G$ be the complex conjugation induced by $\iota_0$, so that $\iota_0(c(a)) = \overline{\iota_0(a)}$ for all $a \in L$. (If $L$ is totally real, then $c = 1$; otherwise $c$ has order~$2$.) Put $C := \langle c \rangle \le G$.

For each integer $n \ge 2$, write $s_n := (-1)^{n-1} \in \{+1, -1\}$ and
\[
  E_n(L) \;:=\; \Ext^1_{\MTM_{\QQ}(L)}\bigl(\QQ(0), \QQ(n)\bigr) \;\cong\; K_{2n-1}(L) \otimes_{\ZZ} \QQ,
\]
using the canonical $G$-equivariant identification with rational algebraic $K$-theory~\cite[(1.6.11)]{DG05}, where $G$ acts on the left by covariant functoriality $g \cdot x := g_*(x)$. In weight $n = 1$, set $s_1 := +1$ and
\[
  E_1(L) \;:=\; \calO_L^\times \otimes_{\ZZ} \QQ \;\hookrightarrow\; L^\times \otimes_{\ZZ} \QQ \;\cong\; \Ext^1_{\MTM_{\QQ}(L)}\bigl(\QQ(0), \QQ(1)\bigr).
\]
When $L$ is fixed, we abbreviate $E_n := E_n(L)$.

\subsection{Carlson extension periods and conjugation equivariance}
\label{subsec:carlson}

For any $n \ge 1$ and $x \in E_n$, represent $x$ by a $2$-step mixed Tate extension
\[
  0 \longrightarrow \QQ(n) \longrightarrow M_x \longrightarrow \QQ(0) \longrightarrow 0
\]
in $\MTM_{\QQ}(L)$. Via the canonical rational graded fiber functor $\omega$ and~\cite[Proposition~2.10]{DG05}, identify $M_{x,\dR} \cong \omega(M_x) \otimes_{\QQ} L$, with canonical basis vector $e_n^{\dR} \in \omega(\QQ(n))$ and the unique Hodge lift $\tilde{e}_0^{\dR} \in \Fil^0 M_{x,\dR}$ of $1 \in \QQ(0)_{\dR}$ (which lies in $\omega(M_x)$ because $\Fil^0 \QQ(n)_{\dR} = 0$ for $n \ge 1$). In the Betti realization at $\iota_0$, take $\QQ(n)_B = (2\pi i)^n \QQ \subset \CC$ with $\QQ$-basis $e_n^B := (2\pi i)^n$, so that the Betti-to-de~Rham comparison $P_{M_x} : M_{x,B,\iota_0} \otimes_{\QQ} \CC \xrightarrow{\sim} M_{x,\dR} \otimes_{L,\iota_0} \CC$ satisfies $P_{M_x}(e_n^B) = (2\pi i)^n e_n^{\dR}$, and its inverse $\comp_{M_x} := P_{M_x}^{-1}$ satisfies $\comp_{M_x}(e_n^{\dR}) = (2\pi i)^{-n} e_n^B$.

Choosing any rational Betti lift $e_0^B \in M_{x,B,\iota_0}$ of $1 \in \QQ(0)_B$, define $z(x) \in \CC$ (well-defined modulo $(2\pi i)^n \QQ$ upon shifting $e_0^B$ by $\QQ \cdot e_n^B$) by
\begin{equation}
\label{eq:carlson-def}
  \comp_{M_x}(\tilde{e}_0^{\dR}) \;=\; e_0^B + \frac{z(x)}{(2\pi i)^n}\, e_n^B.
\end{equation}
Comparing with the convention $P_{M_x}(e_0^B) = \tilde{e}_0^{\dR} + z_{\mathrm{A}}(x)\, e_n^{\dR}$ of~\cite[Corollary~1.3]{Goe26a} on the same matched lifts $(e_0^B, \tilde{e}_0^{\dR})$, applying $P_{M_x}$ to~\eqref{eq:carlson-def} yields $\tilde{e}_0^{\dR} = \tilde{e}_0^{\dR} + (z_{\mathrm{A}}(x) + z(x)) e_n^{\dR}$, hence
\begin{equation}
\label{eq:sign-compat}
  z(x) \;\equiv\; -z_{\mathrm{A}}(x) \pmod{(2\pi i)^n \QQ}.
\end{equation}
Thus $x \mapsto z(x) \bmod (2\pi i)^n \QQ$ is Carlson's extension invariant~\cite{Car80} $\Ext^1_{\MHS}(\QQ(0), \QQ(n)) \xrightarrow{\sim} \CC / (2\pi i)^n \QQ$.

\begin{lemma}[Complex-Conjugation Equivariance and Projection]
\label{lem:conj-equiv}
Let $L/\QQ$ be a finite Galois extension with embedding $\iota_0 : L \hookrightarrow \CC$ and complex conjugation $c \in G = \Gal(L/\QQ)$. For every integer $n \ge 1$ and every $x \in E_n(L)$,
\begin{equation}
\label{eq:conj-equiv}
  z(cx) \;\equiv\; \overline{z(x)} \pmod{(2\pi i)^n \QQ}.
\end{equation}
Define the projection onto the $s_n$-eigenspace of complex conjugation on $\CC$,
\[
  \mathrm{pr}_n(z) \;:=\; \frac{z + s_n \overline{z}}{2} \;=\;
  \begin{cases}
    \RePart(z) & \text{if } n \text{ is odd } (s_n = +1), \\
    i\,\ImPart(z) & \text{if } n \text{ is even } (s_n = -1),
  \end{cases}
\]
and set $\eta_n(x) := \RePart(z(x))$ if $n$ is odd and $\eta_n(x) := \ImPart(z(x))$ if $n$ is even \textup{(so $\mathrm{pr}_n(z(x)) = \eta_n(x)$ for $n$ odd and $i\,\eta_n(x)$ for $n$ even)}. Then:
\begin{enumerate}
\item $\mathrm{pr}_n$ vanishes identically on $(2\pi i)^n \QQ$, so $\eta_n : E_n(L) \to \RR$ is a well-defined $\QQ$-linear functional satisfying $\eta_n(cx) = s_n \eta_n(x)$ for all $x \in E_n(L)$.
\item On the opposite eigenspace $E_n(L)^{(c = -s_n)}$, $\eta_n$ vanishes identically.
\item On the retained eigenspace $E_n(L)^{(c = s_n)}$, for every $x \in E_n(L)^{(c = s_n)}$ there exists $r_x \in \QQ$ such that
\begin{equation}
\label{eq:retained-lift}
  z(x) \;=\; \mathrm{pr}_n(z(x)) + r_x (2\pi i)^n.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Let $c^* M_x = M_{cx}$ be the base change of $M_x$ along $c : \Spec L \to \Spec L$. Since $\iota_0 \circ c = \overline{\iota_0}$, complex conjugation on complex points induces a $\QQ$-linear infinite Frobenius isomorphism $F_\infty : M_{x,B,\iota_0} \xrightarrow{\sim} M_{cx,B,\iota_0}$ that acts on $\QQ(1)_B = H_1(\Gm(\CC), \QQ)$ by $-1$ (reversing orientation of $S^1$), hence acts on $\QQ(n)_B$ by $F_\infty(e_n^B) = (-1)^n e_n^B$. On de~Rham realizations, the $c$-semilinear isomorphism $c_{\dR} : M_{x,\dR} \xrightarrow{\sim} M_{cx,\dR}$ preserves $\Fil^\bullet$ and fixes $1 \in \QQ(0)_{\dR}$, so $c_{\dR}(\tilde{e}_0^{\dR}(M_x)) = \tilde{e}_0^{\dR}(M_{cx})$ by uniqueness of the $\Fil^0$-lift. By functoriality of the Betti--de~Rham comparison under complex conjugation,
\[
  \comp_{M_{cx}} \circ (c_{\dR} \otimes \operatorname{conj}) \;=\; (F_\infty \otimes \operatorname{conj}) \circ \comp_{M_x}.
\]
Evaluating on $\tilde{e}_0^{\dR}(M_x)$ gives
\[
  \comp_{M_{cx}}\bigl(\tilde{e}_0^{\dR}(M_{cx})\bigr)
  \;=\; F_\infty(e_0^B) + \overline{\left(\frac{z(x)}{(2\pi i)^n}\right)} F_\infty(e_n^B).
\]
Because $\overline{(2\pi i)^n} = (-1)^n (2\pi i)^n$ and $F_\infty(e_n^B) = (-1)^n e_n^B$, the two factors of $(-1)^n$ cancel identically:
\[
  \overline{\left(\frac{z(x)}{(2\pi i)^n}\right)} F_\infty(e_n^B) \;=\; \frac{\overline{z(x)}}{(2\pi i)^n}\, e_n^B.
\]
Since $F_\infty(e_0^B) \in M_{cx,B,\iota_0}$ is a rational Betti lift of $1 \in \QQ(0)_B$, this proves~\eqref{eq:conj-equiv}.

Complex conjugation acts on $(2\pi i)^n \QQ$ by $(-1)^n = -s_n$, so $\mathrm{pr}_n((2\pi i)^n \QQ) = 0$. Hence $\eta_n$ is well-defined, and~\eqref{eq:conj-equiv} gives $\mathrm{pr}_n(z(cx)) = \mathrm{pr}_n(\overline{z(x)}) = s_n \mathrm{pr}_n(z(x))$, proving~(1) and~(2). Finally, if $x \in E_n(L)^{(c = s_n)}$, then $cx = s_n x$, so~\eqref{eq:conj-equiv} yields $\overline{z(x)} \equiv s_n z(x) \pmod{(2\pi i)^n \QQ}$, whence
\[
  z(x) - \mathrm{pr}_n(z(x)) \;=\; \frac{z(x) - s_n \overline{z(x)}}{2} \;\in\; \frac{1}{2}(2\pi i)^n \QQ \;=\; (2\pi i)^n \QQ,
\]
establishing~\eqref{eq:retained-lift}.
\end{proof}

\begin{remark}[Weight-$1$ Kummer normalization and numerical check at $L = \QQ(i)$, $n = 2, 3$]
For $n = 1$ and $u \in \calO_L^\times$, the Kummer extension $M_u$ has Carlson period $z(u) \equiv \pm\log \iota_0(u) \pmod{2\pi i\QQ}$ with a uniform global sign independent of $u$, whence $\eta_1(u) = \RePart(z(u)) = \pm\log|\iota_0(u)|$. For higher weights, take $L = \QQ(i)$, where $\dim_{\QQ} K_{2n-1}(\QQ(i))_{\QQ} = 1$ for every $n \ge 2$ and complex conjugation $c(i) = -i$ acts by $s_n = (-1)^{n-1}$. Splitting the power series of $\Li_n(\pm i)$ into even and odd terms illustrates~\eqref{eq:conj-equiv}--\eqref{eq:retained-lift}: at $n = 2$ ($s_2 = -1$), $\Li_2(\pm i) = -\frac{\pi^2}{48} \pm i\,\mathrm{Cat}$ with $-\frac{\pi^2}{48} = \frac{1}{192}(2\pi i)^2 \in (2\pi i)^2\QQ$ and $\ImPart(\Li_2(i)) = \mathrm{Cat}$ (Catalan's constant); at $n = 3$ ($s_3 = +1$), $\Li_3(\pm i) = -\frac{3}{32}\zeta(3) \pm i\frac{\pi^3}{32}$ with $i\frac{\pi^3}{32} = -\frac{1}{256}(2\pi i)^3 \in (2\pi i)^3\QQ$ and $\RePart(\Li_3(i)) = -\frac{3}{32}\zeta(3)$.
\end{remark}

\subsection{Exact comparison with Beilinson, Borel, and Zagier regulators}
\label{subsec:borel-norm}

Let $F$ be any number field of signature $(r_1, r_2)$ ($[F:\QQ] = r_1 + 2r_2$), and let $n \ge 2$ be an integer. Choose representatives $\sigma_1, \dots, \sigma_{d_n(F)} : F \hookrightarrow \CC$ consisting of all real embeddings plus one from each conjugate pair of non-real embeddings when $n$ is odd, or one from each conjugate pair of non-real embeddings when $n$ is even. For each embedding $\sigma : F \hookrightarrow \CC$, let $\eta_{n,\sigma} : E_n(F) \to \RR$ denote the functional of Lemma~\ref{lem:conj-equiv} computed with respect to the Betti realization at $\sigma$ (equivalently, embedding $F \subset L$ inside a finite Galois extension $L/\QQ$ and picking $g \in \Gal(L/\QQ)$ with $(\iota_0 \circ g)|_F = \sigma$, one has $\eta_{n,\sigma}(x) = \eta_n(g \cdot x)$).

In Deligne--Beilinson cohomology, Beilinson's regulator
\[
  \reg_n^{\Be} : K_{2n-1}(F)_{\QQ} \longrightarrow H^1_{\calD}\bigl(\Spec(F \otimes_{\QQ} \RR), \RR(n)\bigr) \cong \RR^{d_n(F)}
\]
realizes every element of $K_{2n-1}(F)_{\QQ}$ by an extension class $x \in E_n(F)$~\cite[journal p.~9 after (1.6.12)]{DG05}. At each embedding $\sigma : F \hookrightarrow \CC$, under the projection
\[
  \CC/(2\pi i)^n\RR \xrightarrow{\ \mathrm{pr}_n\ } (2\pi i)^{n-1}\RR \xrightarrow{\ (2\pi i)^{1-n}\ } \RR
\]
of~\cite[proof of Theorem~6.4.1, pp.~131--132]{HMS17}, the real Hodge class satisfies
\[
  \reg_{n,\sigma}^{\Be}(x) \;=\; \pm (2\pi)^{-(n-1)} \eta_{n,\sigma}(x).
\]
Because $\dim_{\QQ} K_{2n-1}(F)_{\QQ} = d_n(F) = \dim_{\QQ} E_n(F)$ and Beilinson's regulator is injective, any $\QQ$-basis of $K_{2n-1}(F)_{\QQ}$ lifts to a $\QQ$-basis of $E_n(F)$, and changing $\QQ$-basis alters the regulator determinant only by a factor in $\QQ^\times$.

By Borel~\cite[\S6, Theorem~6.2]{Bor77},~\cite{Bor80} and Burgos Gil~\cite[Theorem~9.12, (9.1), p.~80]{BG02}, the unrenormalized Borel regulator lattice has covolume $R_F^1(n) \sim_{\QQ^\times} \pi^{-d_n(F)} \zeta_F^*(1 - n)$, where $\zeta_F^*(1 - n) := \lim_{s \to 1 - n}(s + n - 1)^{-d_n(F)} \zeta_F(s)$. Passing to the renormalized Borel regulator $\reg_n^{\Bo}$ via~\cite[Definition~9.19, Remark~9.20 (9.4)--(9.5), Proposition~9.22, and Corollary~9.23, pp.~84--85]{BG02} gives covolume $R_F^{\Bo}(n) \sim_{\QQ^\times} \zeta_F^*(1 - n)$, and~\cite[Example~10.5, Remark~10.6, and Theorem~10.9]{BG02} yields $\reg_n^{\Bo} = 2\reg_n^{\Be}$. Passing to Zagier's normalization~\cite{Zag91} $\reg_n^{\Zag} \sim_{\QQ^\times} \pi^{n-1} \reg_n^{\Bo} \sim_{\QQ^\times} \eta_n$ multiplies the covolume by $\pi^{(n-1)d_n(F)}$, giving $R_F^{\Zag}(n) \sim_{\QQ^\times} \pi^{(n-1)d_n(F)} \zeta_F^*(1 - n)$.

On the other hand, the functional equation of the completed Dedekind zeta function
\[
  \xi_F(s) \;=\; |\Delta_F|^{s/2} \bigl(\pi^{-s/2}\Gamma(s/2)\bigr)^{r_1} \bigl(2(2\pi)^{-s}\Gamma(s)\bigr)^{r_2} \zeta_F(s) \;=\; \xi_F(1 - s)
\]
gives, for every integer $n \ge 2$ (using $\Gamma(n/2) \in \sqrt{\pi}\,\QQ^\times$ for odd $n$, $\Gamma(n/2) \in \QQ^\times$ and $\Gamma((1-n)/2) \in \sqrt{\pi}\,\QQ^\times$ for even $n$, together with rational residues of $\Gamma$ at non-positive integers),
\begin{equation}
\label{eq:fe-zagier}
  \zeta_F(n)
  \;\sim_{\QQ^\times}\;
  \frac{\pi^{n[F:\QQ] - d_n(F)}}{\sqrt{|\Delta_F|}}\, \zeta_F^*(1 - n)
  \;\sim_{\QQ^\times}\;
  \frac{\pi^{n([F:\QQ] - d_n(F))}}{\sqrt{|\Delta_F|}}\, R_F^{\Zag}(n).
\end{equation}
Equivalently, for any $\QQ$-basis $x_1, \dots, x_{d_n(F)}$ of $E_n(F)$,
\begin{equation}
\label{eq:zeta-det}
  \zeta_F(n)
  \;\sim_{\QQ^\times}\;
  \frac{\pi^{n([F:\QQ] - d_n(F))}}{\sqrt{|\Delta_F|}}
  \cdot
  \det\!\bigl(\eta_{n,\sigma_j}(x_i)\bigr)_{1 \le i,j \le d_n(F)},
\end{equation}
with the empty determinant taken to be~$1$ when $d_n(F) = 0$ (totally real $F$ and even $n$, where~\eqref{eq:zeta-det} is the classical Siegel--Klingen theorem~\cite{Sie37,Kli62,Sie69} $\zeta_F(n) \in \frac{\pi^{n[F:\QQ]}}{\sqrt{|\Delta_F|}}\QQ^\times$). Formula~\eqref{eq:zeta-det} matches the preprint~\cite[\S7.4.1 (26), Proposition~7.15, and Corollary~C]{KRS26b} up to rational factors (e.g., for $F = \QQ(i)$, $n = 2$: $\zeta_{\QQ(i)}(2) = \frac{\pi^2}{6}\mathrm{Cat} \sim_{\QQ^\times} \frac{\pi^{2(2-1)}}{\sqrt{4}}\mathrm{Cat}$; for $F = \QQ$, $n = 3$: $\zeta_{\QQ}(3) = \zeta(3) \sim_{\QQ^\times} \frac{\pi^{3(1-1)}}{\sqrt{1}}\zeta(3)$). Note that Theorem~\ref{thm:main-two-value} and Corollary~\ref{cor:linear-tower} require~\eqref{eq:zeta-det} only up to a nonzero factor in $\Qbar(\pi)^\times$ (while the sharper rational-coset statement in~\eqref{eq:subfield-zeta} uses the rational-factor normalization~\eqref{eq:zeta-det} proved above); in particular, the exact scalar cancellation~\eqref{eq:scalar-cancel} in Theorem~\ref{thm:main-two-value}(2) is deduced independently from exact Dedekind zeta function monomial identities.

\subsection{Joint algebraic independence of eigenspace regulator coordinates}
\label{subsec:joint-eigenspace}

\begin{proposition}[Joint Independence of Eigenspace Periods over $\Qbar(\pi)$]
\label{prop:joint-eigenspace}
Let $L/\QQ$ be a finite Galois extension with embedding $\iota_0 : L \hookrightarrow \Qbar \subset \CC$ and complex conjugation $c \in G = \Gal(L/\QQ)$. Let $S \subset \ZZ_{\ge 1}$ be any finite set of positive integers, and for each $n \in S$ choose a $\QQ$-basis $\calB_n = \{x_{n,1}, \dots, x_{n,k_n}\}$ of $E_n(L)^{(c = s_n)}$. Building on~\cite[Corollary~1.3]{Goe26a} for $\MTM_{\QQ}(L)$, the real numbers
\[
  \bigl\{\, \eta_n(x_{n,j}) \;:\; n \in S,\ 1 \le j \le k_n \,\bigr\}
\]
are algebraically independent over $\Qbar(\pi)$.
\end{proposition}

\begin{proof}
For each $n \in S$, the classes $x_{n,1}, \dots, x_{n,k_n} \in E_n(L)$ are $\QQ$-linearly independent inside $\Ext^1_{\MTM_{\QQ}(L)}(\QQ(0), \QQ(n))$. Applying~\cite[Corollary~1.3]{Goe26a} to $S$ and the families $\calB_n$ ($n \in S$) yields joint algebraic independence over $\Qbar(\pi)$ of the $\sum_{n \in S} k_n$ complex numbers $\{z_{\mathrm{A}}(x_{n,j}) : n \in S,\ 1 \le j \le k_n\}$. By~\eqref{eq:sign-compat} and Lemma~\ref{lem:conj-equiv}(3) (\eqref{eq:retained-lift}), since each $x_{n,j} \in E_n(L)^{(c = s_n)}$,
\[
  -z_{\mathrm{A}}(x_{n,j}) \;\equiv\; z(x_{n,j}) \;=\; \mathrm{pr}_n\bigl(z(x_{n,j})\bigr) + r_{n,j} (2\pi i)^n \pmod{(2\pi i)^n \QQ}
\]
for some $r_{n,j} \in \QQ$, where $\mathrm{pr}_n(z(x_{n,j})) = \eta_n(x_{n,j})$ if $n$ is odd and $i\,\eta_n(x_{n,j})$ if $n$ is even. Because $-1, i \in \Qbar^\times$ and $(2\pi i)^n \QQ \subset \Qbar(\pi)$, each $\eta_n(x_{n,j})$ differs from $z_{\mathrm{A}}(x_{n,j})$ by an invertible affine transformation over $\Qbar(\pi)$. Hence
\[
  \Qbar\bigl(\pi,\ \{\eta_n(x_{n,j})\}\bigr) \;=\; \Qbar\bigl(\pi,\ \{z_{\mathrm{A}}(x_{n,j})\}\bigr)
\]
has transcendence degree $\sum_{n \in S} k_n$ over $\Qbar(\pi)$, proving the proposition.
\end{proof}

\section{Wedderburn block decomposition and generic Artin--Borel determinants}
\label{sec:wedderburn}

Keep $L/\QQ$, $\iota_0$, $G = \Gal(L/\QQ)$, $c \in G$, and $C = \langle c \rangle$. For each integer $n \ge 2$ (with $s_n = (-1)^{n-1}$), define the $\QQ$-vector space
\[
  W_n \;:=\; \bigl\{\, f : G \to \QQ \;:\; f(cg) = s_n f(g) \text{ for all } g \in G \,\bigr\},
  \qquad (h \cdot f)(g) \;:=\; f(gh) \quad (h, g \in G).
\]
In weight $n = 1$, set
\[
  W_1 \;:=\; \Bigl\{\, f : G \to \QQ \;:\; f(cg) = f(g) \text{ for all } g \in G,\ \sum_{g \in G} f(g) = 0 \,\Bigr\},
\]
omitting the trivial constituent $\one$. Right translation in the argument defines a left $\QQ[G]$-module structure on $W_n$. For $n \ge 2$, $W_n = \Ind_C^G(\varepsilon_n)$ when $c \neq 1$ (where $\varepsilon_n(c) = s_n$), whereas when $c = 1$ ($L$ totally real), $W_n = \QQ[G]$ for odd $n \ge 3$ and $W_n = 0$ for even $n \ge 2$.

Define the regulator map $R_n : E_n \to W_n \otimes_{\QQ} \RR$ by
\[
  \bigl(R_n(x)\bigr)(g) \;:=\; \eta_n(g \cdot x) \qquad (x \in E_n,\ g \in G).
\]
By Lemma~\ref{lem:conj-equiv}(1), $\eta_n(cg \cdot x) = s_n \eta_n(g \cdot x)$, so $R_n(x) \in W_n \otimes_{\QQ} \RR$ (and for $n = 1$, $\sum_{g \in G} \eta_1(g \cdot u) = \pm\sum_{g \in G} \log|\iota_0(g(u))| = \pm\log|N_{L/\QQ}(u)| = 0$, so $R_1(x) \in W_1 \otimes_{\QQ} \RR$). For all $h, g \in G$,
\[
  \bigl(R_n(h \cdot x)\bigr)(g) \;=\; \eta_n(gh \cdot x) \;=\; \bigl(R_n(x)\bigr)(gh) \;=\; \bigl(h \cdot R_n(x)\bigr)(g),
\]
so $R_n$ is $G$-equivariant. By Borel's regulator theorem~\cite{Bor74,Bor77} (and Dirichlet's unit theorem for $n = 1$), $R_n \otimes \RR : E_n \otimes_{\QQ} \RR \xrightarrow{\sim} W_n \otimes_{\QQ} \RR$ is an isomorphism of $\RR[G]$-modules. By equality of characters in characteristic~$0$, there exists a $\QQ[G]$-module isomorphism $\psi_n : W_n \xrightarrow{\sim} E_n$. Fix such an isomorphism $\psi_n$ for each $n \ge 1$, and set
\[
  T_n \;:=\; R_n \circ \psi_n \;\in\; \End_{\RR[G]}(W_n \otimes_{\QQ} \RR).
\]

\subsection{Frobenius reciprocity and joint genericity}
\label{subsec:frob-generic}

\begin{lemma}[Frobenius Reciprocity and Joint Genericity]
\label{lem:frob-generic}
Let $L/\QQ$ be a finite Galois extension with $G = \Gal(L/\QQ)$ and complex conjugation $c \in G$. For every integer $n \ge 1$, evaluation at $1 \in G$ defines a $\QQ$-linear isomorphism
\[
  \ev_1 : \Hom_{\QQ[G]}(E_n, W_n) \xrightarrow{\ \sim\ } \bigl(E_n^{(c = s_n)}\bigr)^*,
  \qquad
  \Phi \longmapsto \bigl(x \mapsto \Phi(x)(1)\bigr),
\]
with inverse $\ell \mapsto \Phi_\ell$, $\Phi_\ell(x)(g) := \ell(g \cdot x)$ \textup{(extending $\ell$ by~$0$ on $E_n^{(c = -s_n)}$)}. Consequently, building on~\cite[Corollary~1.3]{Goe26a}, for any finite set $S \subset \ZZ_{\ge 1}$, the tuple
\[
  (T_n)_{n \in S} \;\in\; \bigoplus_{n \in S} \End_{\Qbar[G]}(W_n \otimes_{\QQ} \Qbar) \otimes_{\Qbar} \CC
\]
is jointly generic over $\Qbar(\pi)$: in any $\Qbar$-basis of $\bigoplus_{n \in S} \End_{\Qbar[G]}(W_n \otimes_{\QQ} \Qbar)$, its coordinates are algebraically independent over $\Qbar(\pi)$.
\end{lemma}

\begin{proof}
For $n \ge 2$ and $\Phi \in \Hom_{\QQ[G]}(E_n, W_n)$, setting $\ell(x) := \Phi(x)(1)$ gives
\[
  \ell(cx) \;=\; \Phi(cx)(1) \;=\; (c \cdot \Phi(x))(1) \;=\; \Phi(x)(c) \;=\; s_n \Phi(x)(1) \;=\; s_n \ell(x),
\]
so $\ell$ vanishes on $E_n^{(c = -s_n)}$ and $\Phi(x)(g) = (g \cdot \Phi(x))(1) = \ell(g \cdot x)$. Conversely, any $\ell \in (E_n^{(c = s_n)})^*$ extended by~$0$ on $E_n^{(c = -s_n)}$ satisfies $\ell(cx) = s_n \ell(x)$, so $\Phi_\ell(x)(cg) = s_n \Phi_\ell(x)(g)$ and $\Phi_\ell$ is $G$-equivariant with $\ev_1(\Phi_\ell) = \ell$. For $n = 1$, every $G$-map $E_1 \to \QQ[C \backslash G]$ (functions satisfying $f(cg) = f(g)$) automatically lands in the sum-zero subspace $W_1$ because $E_1$ has no trivial $G$-constituent ($E_1^G = \ZZ^\times \otimes_{\ZZ} \QQ = 0$).

Under $\ev_1$, the regulator $R_n$ corresponds precisely to $\eta_n|_{E_n^{(c = s_n)}}$. Since $\ev_1$ and right composition with $\psi_n : W_n \xrightarrow{\sim} E_n$ are $\QQ$-linear isomorphisms, Proposition~\ref{prop:joint-eigenspace} implies that the coordinates of $(T_n)_{n \in S}$ in any $\Qbar$-basis of $\bigoplus_{n \in S} \End_{\Qbar[G]}(W_n \otimes_{\QQ} \Qbar)$ are algebraically independent over $\Qbar(\pi)$.
\end{proof}

\subsection{Wedderburn splitting over \texorpdfstring{$\Qbar$}{Q-bar} and proof of \texorpdfstring{Theorem~\ref{thm:wedderburn-factorization}}{Theorem 1.2}}
\label{subsec:wedderburn-split}

For each $n \ge 1$ and $\rho \in \widehat{G}$, let
\[
  M_{n,\rho} \;:=\; \Hom_{\Qbar[G]}(\rho,\, W_n \otimes_{\QQ} \Qbar).
\]
By Frobenius reciprocity (and checking $c = 1$ directly), $\dim_{\Qbar} M_{n,\rho} = m_{n,\rho}$ matches~\eqref{eq:mult-def}, so $I_n = \{\rho \in \widehat{G} : m_{n,\rho} > 0\}$. Because $\Qbar$ is algebraically closed, Schur's lemma gives $\End_{\Qbar[G]}(\rho) = \Qbar \cdot \id_\rho$ for \emph{every} $\rho \in \widehat{G}$---regardless of its Frobenius--Schur indicator (orthogonal, symplectic, or non-self-dual $\rho \not\cong \bar{\rho}$) or its Schur index over $\QQ$. Wedderburn's decomposition therefore yields canonical $\Qbar$-isomorphisms
\begin{equation}
\label{eq:wedderburn-space}
  W_n \otimes_{\QQ} \Qbar \;\cong\; \bigoplus_{\rho \in I_n} \rho \otimes_{\Qbar} M_{n,\rho},
\end{equation}
and
\begin{equation}
\label{eq:wedderburn-end}
  \End_{\Qbar[G]}(W_n \otimes_{\QQ} \Qbar)
  \;\xrightarrow{\ \sim\ }\;
  \bigoplus_{\rho \in I_n} \End_{\Qbar}(M_{n,\rho})
  \;\cong\;
  \bigoplus_{\rho \in I_n} \Mat_{m_{n,\rho}}(\Qbar),
\end{equation}
with dimension check $\sum_{\rho \in I_n} m_{n,\rho}^2 = \dim_{\QQ} W_n^{(c = s_n)} = \dim_{\QQ} E_n^{(c = s_n)}$.

Fix a $\Qbar$-basis of each $M_{n,\rho}$, write $T_n = \bigoplus_{\rho \in I_n} (\id_\rho \otimes X_{n,\rho})$ with $X_{n,\rho} \in \Mat_{m_{n,\rho}}(\CC)$, and define the \emph{generic Artin--Borel block determinant}
\[
  D_{n,\rho} \;:=\; \det(X_{n,\rho}) \in \CC \qquad (\rho \in I_n).
\]
Notice that $D_{n,\rho}$ is independent of the choice of $\Qbar$-basis of $M_{n,\rho}$, while changing the fixed $\QQ[G]$-isomorphism $\psi_n : W_n \xrightarrow{\sim} E_n$ multiplies $T_n$ on the right by an invertible element of $\End_{\QQ[G]}(W_n)$, rescaling each $D_{n,\rho}$ only by a nonzero constant in $\Qbar^\times$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  x=0.96cm, y=1.0cm,
  font=\footnotesize,
  >=Stealth,
  every node/.style={inner sep=2pt}
]
\definecolor{evenBlueFill}{HTML}{DCE8F5}
\definecolor{evenBlueEdge}{HTML}{1F5C99}
\definecolor{oddGreenFill}{HTML}{D4EDDC}
\definecolor{oddGreenEdge}{HTML}{1E6B3C}
\definecolor{bothTealFill}{HTML}{C6E5DF}
\definecolor{bothTealEdge}{HTML}{125A52}
\definecolor{accentAmber}{HTML}{B34700}

\begin{scope}[xshift=0cm]
  \node[anchor=base, font=\scriptsize\bfseries] at (3.60, 5.76) {\strut (a) Parity covering $I_p \cup I_q = \widehat{G}$ ($p$ even, $q$ odd)};

  \draw[rounded corners=3pt, draw=black!55, fill=black!2, line width=0.75pt] (0.0, 1.66) rectangle (7.20, 5.52);
  \node[anchor=north, font=\fontsize{6.2}{7.2}\selectfont] at (3.60, 5.44) {\textbf{All irreps $\widehat{G}$}\;\;{\color{accentAmber}(outside $I_p \cup I_q$: \textbf{EMPTY})}};

  \begin{scope}
    \fill[evenBlueFill, fill opacity=0.75] (2.52, 3.58) ellipse [x radius=1.70, y radius=1.38];
    \fill[oddGreenFill, fill opacity=0.75] (4.68, 3.58) ellipse [x radius=1.70, y radius=1.38];
    \begin{scope}
      \clip (2.52, 3.58) ellipse [x radius=1.70, y radius=1.38];
      \fill[bothTealFill] (4.68, 3.58) ellipse [x radius=1.70, y radius=1.38];
    \end{scope}
    \draw[evenBlueEdge, line width=1.1pt] (2.52, 3.58) ellipse [x radius=1.70, y radius=1.38];
    \draw[oddGreenEdge, line width=1.1pt] (4.68, 3.58) ellipse [x radius=1.70, y radius=1.38];
  \end{scope}

  \node[align=center, font=\fontsize{5.1}{6.1}\selectfont, text=evenBlueEdge] at (1.94, 3.58) {%
    \textbf{$I_p$ ($p$ even)}\\[1pt]
    $\rho^{(c=-1)} \neq 0$\\[2pt]
    {\fontsize{4.3}{5.1}\selectfont e.g.\ $\operatorname{sgn} \in \widehat{S_3}$,}\\
    {\fontsize{4.3}{5.1}\selectfont $\chi_F$ (imag.\ quad.)}%
  };

  \node[align=center, font=\fontsize{5.1}{6.1}\selectfont, text=oddGreenEdge] at (5.26, 3.58) {%
    \textbf{$I_q$ ($q$ odd)}\\[1pt]
    $\rho^{(c=+1)} \neq 0$\\[2pt]
    {\fontsize{4.3}{5.1}\selectfont \textbf{always} $\mathbf{1} \in I_q$}\\
    {\fontsize{4.3}{5.1}\selectfont ($\dim \mathbf{1}^H = 1$)}%
  };

  \node[align=center, font=\fontsize{4.6}{5.5}\selectfont, text=bothTealEdge] at (3.60, 3.58) {%
    \textbf{$I_p \cap I_q$}\\[1pt]
    both\\
    signs\\[1pt]
    {\fontsize{4.2}{5.0}\selectfont (e.g.\ $V_2$)}%
  };

  \node[anchor=south, font=\fontsize{5.6}{6.4}\selectfont, text=accentAmber] at (3.60, 1.74) {Every $\rho \in \widehat{G}$ has $m_{p,\rho} + m_{q,\rho} = \dim\rho > 0$};

  \draw[rounded corners=2.5pt, draw=oddGreenEdge, fill=oddGreenFill!60, line width=0.8pt] (0.0, 0.00) rectangle (7.20, 1.44);
  \node[align=center, font=\scriptsize, scale=0.75, text=oddGreenEdge!85!black] at (3.60, 0.72) {%
    \textbf{Exact Scalar Cancellation \& Ideal Equality (Thm.\ 1.1(2)):}\\[2.5pt]
    $\sum \alpha_j w_j = \sum \beta_j w_j \iff \prod \zeta_{F_j}(s)^{\alpha_j} = \prod \zeta_{F_j}(s)^{\beta_j}$ ($\widehat{G}$ covered)\\[2pt]
    $\implies I_{\overline{\mathbb{Q}}(\pi)}(Z_{p,q}(F_1),\dots,Z_{p,q}(F_r)) = I_{\overline{\mathbb{Q}}(\pi)}(\zeta_{F_1}(s),\dots,\zeta_{F_r}(s))$%
  };
\end{scope}

\begin{scope}[xshift=7.75cm]
  \node[anchor=base, font=\scriptsize\bfseries] at (3.55, 5.76) {\strut (b) Wedderburn blocks of $T_n|_{W_n^H}$ (Thm.\ 1.2)};

  \draw[rounded corners=3pt, draw=black!50, fill=black!2, line width=0.75pt] (0.0, 1.66) rectangle (7.10, 5.52);
  \node[anchor=north, font=\scriptsize] at (3.55, 5.44) {$W_n^H \otimes_{\mathbb{Q}} \overline{\mathbb{Q}} \;\cong\; \bigoplus_{\rho \in I_n} \rho^H \otimes_{\bar{\mathbb{Q}}} M_{n,\rho}$};

  \draw[line width=1.05pt, black!75] (0.32, 4.80) -- (0.18, 4.80) -- (0.18, 2.16) -- (0.32, 2.16);
  \draw[line width=1.05pt, black!75] (3.12, 4.80) -- (3.26, 4.80) -- (3.26, 2.16) -- (3.12, 2.16);

  \fill[oddGreenFill] (0.38, 4.02) rectangle (1.00, 4.60);
  \draw[oddGreenEdge, line width=0.8pt] (0.38, 4.02) rectangle (1.00, 4.60);
  \node[font=\fontsize{5.4}{6.2}\selectfont\bfseries, text=oddGreenEdge] at (0.69, 4.31) {$X_{n,\rho_1}$};

  \fill[oddGreenFill] (1.04, 3.40) rectangle (1.66, 3.98);
  \draw[oddGreenEdge, line width=0.8pt] (1.04, 3.40) rectangle (1.66, 3.98);
  \node[font=\fontsize{5.4}{6.2}\selectfont\bfseries, text=oddGreenEdge] at (1.35, 3.69) {$X_{n,\rho_1}$};

  \draw[dashed, oddGreenEdge, line width=0.65pt] (0.32, 3.34) rectangle (1.72, 4.66);

  \fill[evenBlueFill] (1.86, 2.32) rectangle (2.74, 3.22);
  \draw[evenBlueEdge, line width=0.85pt] (1.86, 2.32) rectangle (2.74, 3.22);
  \node[font=\scriptsize\bfseries, text=evenBlueEdge] at (2.30, 2.77) {$X_{n,\rho_2}$};

  \node[font=\scriptsize, text=black!40] at (2.30, 4.48) {$0$};
  \node[font=\scriptsize, text=black!40] at (1.02, 2.72) {$0$};

  \node[anchor=west, draw=oddGreenEdge, fill=white, rounded corners=2pt, inner xsep=3.0pt, inner ysep=2.4pt, align=left, font=\fontsize{5.8}{6.9}\selectfont] (ann1) at (3.62, 4.10) {%
    \textbf{Multiplicity (exponent):}\\
    $\dim_{\bar{\mathbb{Q}}} \rho^H$ identical copies\\
    $\implies D_{n,\rho}^{\,\dim\rho^H}$ in $\det$%
  };
  \draw[preaction={draw=white, line width=2.4pt}, -{Stealth[length=1.9mm,width=1.4mm]}, line width=0.8pt, oddGreenEdge] (ann1.west) -- (1.76, 4.10);

  \node[anchor=west, draw=evenBlueEdge, fill=white, rounded corners=2pt, inner xsep=2.8pt, inner ysep=2.2pt, align=left, font=\fontsize{5.4}{6.4}\selectfont] (ann2) at (3.62, 2.70) {%
    \textbf{Block size (generic):}\\
    $m_{n,\rho} = \dim \rho^{(c = s_n)}$\\
    $X_{n,\rho} \in \mathrm{Mat}_{m_{n,\rho}}$\\
    $D_{n,\rho} := \det(X_{n,\rho})$%
  };
  \draw[preaction={draw=white, line width=2.4pt}, -{Stealth[length=1.9mm,width=1.4mm]}, line width=0.8pt, evenBlueEdge] (ann2.west) -- (2.78, 2.70);

  \draw[rounded corners=2.5pt, draw=accentAmber!80, fill=accentAmber!6, line width=0.75pt] (0.0, 0.00) rectangle (7.10, 1.44);
  \node[align=center, font=\scriptsize, scale=0.74] at (3.55, 0.72) {%
    \textbf{Subfield product:}\; $\zeta_F(n) = a_{F,n}\prod_{\rho \in I_n} D_{n,\rho}^{\,\dim\rho^H}$\; ($a_{F,n} \in \overline{\mathbb{Q}}(\pi)^\times$)\\[2.5pt]
    {\color{black!80}\textbf{Example} $F = \mathbb{Q}(\sqrt[3]{2})$ ($S_3$, $H = \langle c \rangle$):}\\[1.5pt]
    {\color{black!80}$\zeta_F(2) = a_{F,2}\, D_{2,V_2}$,\qquad $\zeta_F(3) = a_{F,3}\, D_{3,\mathbf{1}}\, D_{3,V_2}$}%
  };
\end{scope}

\end{tikzpicture}
\caption{Parity coverage and Wedderburn block factorization in Theorems~\ref{thm:wedderburn-factorization} and~\ref{thm:main-two-value}. Left: complex conjugation $c \in G$ decomposes every irreducible $\rho \in \widehat{G}$ into $\rho^{(c=+1)} \oplus \rho^{(c=-1)}$, forcing $m_{q,\rho} + m_{p,\rho} = \dim \rho > 0$ and hence $I_p \cup I_q = \widehat{G}$ for any opposite-parity $p, q \ge 2$. Right: on $H$-invariants $W_n^H \otimes \Qbar$, the generic regulator endomorphism splits into independent blocks $X_{n,\rho}$ of size $m_{n,\rho} \times m_{n,\rho}$ repeated with multiplicity $\dim \rho^H$, giving $\det(T_n|_{W_n^H}) = \prod_{\rho \in I_n} D_{n,\rho}^{\dim \rho^H}$.}
\label{fig:wedderburn-parity}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:wedderburn-factorization}]
\emph{(1)} By Lemma~\ref{lem:frob-generic} and~\eqref{eq:wedderburn-end}, all matrix entries $(X_{n,\rho})_{i,j}$ ($n \in S$, $\rho \in I_n$, $1 \le i,j \le m_{n,\rho}$) are jointly algebraically independent over $\Qbar(\pi)$. If a polynomial $P((Y_{n,\rho})) \in \Qbar(\pi)[Y_{n,\rho}]$ vanishes at $Y_{n,\rho} = \det(X_{n,\rho})$, then it vanishes identically as a polynomial in the independent indeterminates $(X_{n,\rho})_{i,j}$. Specializing each $m_{n,\rho} \times m_{n,\rho}$ matrix $X_{n,\rho}$ (note $m_{n,\rho} \ge 1$ for $\rho \in I_n$) to $\diag(t_{n,\rho}, 1, \dots, 1)$ gives $\det(X_{n,\rho}) = t_{n,\rho}$ and hence $P((t_{n,\rho})) \equiv 0$, forcing $P \equiv 0$.

\medskip
\emph{(2)} Fix $H \le G$ and $F = L^H$. Taking $H$-invariants in~\eqref{eq:wedderburn-space} yields
\[
  W_n^H \otimes_{\QQ} \Qbar \;\cong\; \bigoplus_{\rho \in I_n} \rho^H \otimes_{\Qbar} M_{n,\rho},
\]
on which $T_n$ acts as $\bigoplus_{\rho \in I_n} (\id_{\rho^H} \otimes X_{n,\rho})$ (Figure~\ref{fig:wedderburn-parity}, right). Taking determinants gives
\begin{equation}
\label{eq:det-invariants}
  \det\!\left(T_n \big|_{W_n^H \otimes_{\QQ} \CC}\right)
  \;=\; \prod_{\rho \in I_n} \det(X_{n,\rho})^{\dim_{\Qbar} \rho^H}
  \;=\; \prod_{\rho \in I_n} D_{n,\rho}^{\,\dim \rho^H}.
\end{equation}
(Notice the structural distinction: $m_{n,\rho} = \dim \rho^{(c = s_n)}$ is the \emph{size} of the block $X_{n,\rho}$, whereas $\dim \rho^H$ is the \emph{exponent} of $D_{n,\rho}$.)

For $n \ge 2$, restriction (base change) and transfer yield $E_n(F) \xrightarrow{\sim} E_n(L)^H$~\cite[(2.16.2)]{DG05} (since $L/F$ is Galois even for non-normal $H$), so the fixed $\QQ[G]$-isomorphism $\psi_n$ restricts to a $\QQ$-linear isomorphism $\psi_n|_{W_n^H} : W_n^H \xrightarrow{\sim} E_n(L)^H \cong E_n(F)$. Meanwhile, $W_n^H$ consists of functions on the cosets $gH \in G/H$ (bijective with the embeddings $\sigma_{gH} = (\iota_0 \circ g)|_F : F \hookrightarrow \CC$) satisfying $f(cgH) = s_n f(gH)$, so a $\QQ$-basis of $W_n^H$ is indexed by the $d_n(F)$ representatives $\sigma_1, \dots, \sigma_{d_n(F)}$ of Section~\ref{subsec:borel-norm}. In these rational bases, the matrix of $T_n|_{W_n^H}$ is $(\eta_{n,\sigma_j}(x_i))_{1 \le i,j \le d_n(F)}$ (up to transposition, which preserves the determinant) for a $\QQ$-basis $\{x_i\}$ of $E_n(F)$. Comparing~\eqref{eq:det-invariants} with~\eqref{eq:zeta-det} proves~\eqref{eq:subfield-zeta}.

For $n = 1$, $E_1(L)^H = \calO_F^\times \otimes_{\ZZ} \QQ$. Because $c$ fixes each real coset and swaps each conjugate pair $(gH, cgH)$ of complex cosets, the sum-zero space $W_1^H$ consists of functions on the $r_1(F) + r_2(F)$ infinite places of $F$ satisfying the weighted sum-zero relation $\sum_{v \text{ real}} f(v) + 2\sum_{v \text{ complex}} f(v) = 0$. Since $\Reg(F)$ is the absolute value of any $(r_1(F) + r_2(F) - 1) \times (r_1(F) + r_2(F) - 1)$ minor of the weighted log-unit matrix $(\delta_v \log|\sigma_v(u_i)|)$ ($\delta_v = 1$ for real $v$ and $\delta_v = 2$ for complex $v$), multiplying complex rows by~$2$ and omitting one place rescales the determinant by a nonzero rational number, yielding~\eqref{eq:subfield-reg} and, via the analytic class number formula, the residue relation.
\end{proof}

\begin{remark}[Complex conjugate pairs and Schur-index-$2$ irreducibles]
Although $T_n$ is defined over $\RR$, non-self-dual conjugate irreducibles $\rho \not\cong \bar{\rho}$ still yield algebraically independent complex numbers $D_{n,\rho}$ and $D_{n,\bar{\rho}}$ over $\Qbar(\pi)$: for instance, when $G = C_3$ and $n = 3$, $(t_0 + t_1 + t_2,\; t_0 + \zeta_3 t_1 + \zeta_3^2 t_2,\; t_0 + \zeta_3^2 t_1 + \zeta_3 t_2)$ ($\zeta_3 = e^{2\pi i/3}$) is an invertible $3 \times 3$ Vandermonde $\Qbar$-linear transformation of three algebraically independent real numbers $t_0, t_1, t_2$. Likewise, for any rational isotypic component indexed by a $\Gal(\Qbar/\QQ)$-orbit $\mathcal{O} \subseteq I_n$, extending scalars of its rational endomorphism algebra to $\Qbar$ splits it as $\prod_{\rho \in \mathcal{O}} \Mat_{m_{n,\rho}}(\Qbar)$, handling all Schur-index-$2$ and non-rational characters uniformly. No equivariant Tamagawa or Stark conjecture identifying individual $D_{n,\rho}$ with nonabelian Artin $L$-values is needed anywhere.
\end{remark}

\section{Dedekind zeta relation ideals, two-value recognition, and tower independence}
\label{sec:main-proofs}

We first record the classical binomial structure of polynomial relations among Dedekind zeta functions on $\RePart(s) > 1$. Multiplicative independence of irreducible Artin $L$-functions goes back to Artin~\cite[Satz~5, p.~106]{Art24}; stronger algebraic-independence theorems over $\CC$ and over meromorphic functions of order $< 1$ appear in Nicolae~\cite[Corollary~4]{Nic01} and Cimpoea\c{s}--Nicolae~\cite{CN19}. Below is a short self-contained proof on $\RePart(s) > 1$ avoiding any assumption of meromorphic continuation of general Artin $L$-functions.

\begin{lemma}[Algebraic Independence of Irreducible Artin $L$-Functions on $\RePart(s) > 1$]
\label{lem:artin-indep}
For any finite Galois extension $L/\QQ$ with $G = \Gal(L/\QQ)$, the Artin $L$-functions $\{L(\rho, s) : \rho \in \widehat{G}\}$ are algebraically independent over $\CC$ as holomorphic functions on the half-plane $\RePart(s) > 1$. Consequently, for any subgroups $H_1, \dots, H_r \le G$ \textup{($F_j = L^{H_j}$)}, the ideal of polynomial relations over $\CC$ \textup{(and over $\Qbar(\pi)$)} satisfied by $(\zeta_{F_1}(s), \dots, \zeta_{F_r}(s))$ on $\RePart(s) > 1$ \textup{(equivalently on $\CC$)} is generated by binomials:
\begin{equation}
\label{eq:zeta-binomial-ideal}
  I_{\CC}\bigl(\zeta_{F_1}(s), \dots, \zeta_{F_r}(s)\bigr)
  \;=\;
  \Bigl\langle\, Y^\alpha - Y^\beta \;:\; \alpha, \beta \in \ZZ_{\ge 0}^r,\ \prod_{j=1}^r \zeta_{F_j}(s)^{\alpha_j} = \prod_{j=1}^r \zeta_{F_j}(s)^{\beta_j} \,\Bigr\rangle.
\end{equation}
\end{lemma}

\begin{proof}
Distinct monomials $\prod_{\rho \in \widehat{G}} L(\rho, s)^{e_\rho}$ ($e_\rho \in \ZZ_{\ge 0}$) are the Artin $L$-functions $L(V_i, s)$ of finite-dimensional representations $V_i = \bigoplus_\rho \rho^{\oplus e_\rho}$ with pairwise distinct characters $\chi_i$ (the empty monomial giving $V_0 = 0$, $L(0, s) = 1$). Suppose $\sum_{i=1}^m \kappa_i L(V_i, s) \equiv 0$ on $\RePart(s) > 1$ with $\kappa_i \in \CC$. For any integer $a \ge 0$ and any tuple $(g_1, \dots, g_a) \in G^a$, Chebotarev's density theorem~\cite{Che26} supplies pairwise distinct unramified rational primes $\ell_1, \dots, \ell_a$ with $\Frob_{\ell_k}$ in the conjugacy class of $g_k$. The Dirichlet coefficient of $(\ell_1 \cdots \ell_a)^{-s}$ in $L(V_i, s)$ equals $\prod_{k=1}^a \chi_i(g_k)$ (and~$1$ when $a = 0$). By uniqueness of Dirichlet series on $\RePart(s) > 1$, $\sum_{i=1}^m \kappa_i \prod_{k=1}^a \chi_i(g_k) = 0$ for all $a \ge 0$ and all $(g_1, \dots, g_a) \in G^a$, so $\sum_{i=1}^m \kappa_i Q((\chi_i(g))_{g \in G}) = 0$ for every polynomial $Q$ in $|G|$ variables. Since the vectors $(\chi_i(g))_{g \in G} \in \CC^{|G|}$ are pairwise distinct, Lagrange interpolation forces $\kappa_i = 0$ for all $i$.

By Artin formalism (including all ramified Euler factors: at any rational prime $\ell$, the inertia-invariant subspace $\CC[G/H_j]^{I_\ell^{\mathrm{in}}}$ has a basis of $I_\ell^{\mathrm{in}}$-orbit sums, and each decomposition-group orbit, corresponding to a prime $\frakp$ of $F_j$ above $\ell$, splits into $f(\frakp|\ell)$ inertia orbits permuted cyclically by $\Frob_\ell$, contributing $(1 - \ell^{-f(\frakp|\ell)s})^{-1}$), we have the exact identity of Euler products on $\RePart(s) > 1$,
\begin{equation}
\label{eq:artin-fact}
  \zeta_{F_j}(s) \;=\; L\bigl(\Ind_{H_j}^G \one,\, s\bigr) \;=\; \prod_{\rho \in \widehat{G}} L(\rho, s)^{\,\dim \rho^{H_j}}.
\end{equation}
Because $\{L(\rho, s)\}_{\rho \in \widehat{G}}$ are algebraically independent over $\CC$ on $\RePart(s) > 1$, grouping terms of any relation $\sum_\alpha \kappa_\alpha \prod_j \zeta_{F_j}(s)^{\alpha_j} \equiv 0$ by their exponent vector in $\ZZ_{\ge 0}^{\widehat{G}}$ forces $\sum_\alpha \kappa_\alpha = 0$ on each collision class, expressing the polynomial as a $\CC$-linear combination of binomials $Y^\alpha - Y^\beta$ with $\sum_j \alpha_j \dim \rho^{H_j} = \sum_j \beta_j \dim \rho^{H_j}$ for all $\rho \in \widehat{G}$. By~\eqref{eq:artin-fact} and analytic continuation of Dedekind zeta functions, this holds if and only if $\prod_j \zeta_{F_j}(s)^{\alpha_j} = \prod_j \zeta_{F_j}(s)^{\beta_j}$ identically on $\CC$, proving~\eqref{eq:zeta-binomial-ideal}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main-two-value}]
\emph{(1)} By Theorem~\ref{thm:wedderburn-factorization}(1), the elements $\{D_{n,\rho} : n \in S \cup \{1\},\ \rho \in I_n\}$ are algebraically independent over $A := \Qbar(\pi)$. For each $(j, n) \in \calP$, let $v_{j,n} \in \bigoplus_{m \in S} \ZZ^{I_m}$ be the vector supported in the $n$-th summand with $(n, \rho)$-coordinate $\dim \rho^{H_j}$. By Theorem~\ref{thm:wedderburn-factorization}(2), $a_{F_j,n}^{-1} \zeta_{F_j}(n) = D^{v_{j,n}}$ is a monomial in $\{D_{n,\rho}\}$ with exponent vector $v_{j,n}$.

For any finite list of monomials $M_1 = D^{u_1}, \dots, M_k = D^{u_k}$ in algebraically independent indeterminates over $A$, a polynomial $\sum_\alpha \kappa_\alpha M^\alpha = \sum_w (\sum_{\sum \alpha_i u_i = w} \kappa_\alpha) D^w$ vanishes if and only if $\sum_{\sum \alpha_i u_i = w} \kappa_\alpha = 0$ for every $w$. Subtracting one representative $\alpha^{(w)}$ per collision class writes the relation as a linear combination of binomials $Y^\alpha - Y^\beta$ with $\sum \alpha_i u_i = \sum \beta_i u_i$. Moreover, if $\{u_i : i \in J\}$ is a $\QQ$-basis of $\spanQ_{\QQ}\{u_1, \dots, u_k\}$, then $\{M_i : i \in J\}$ satisfies no nontrivial binomial relation (hence is algebraically independent over $A$), whereas every $M_\ell$ satisfies a nonzero power relation $M_\ell^N = \prod_{i \in J} M_i^{e_i}$ (hence is algebraic over $A(M_i : i \in J)$). Thus $\trdeg_A A(M_1, \dots, M_k) = \rank_{\QQ}\{u_1, \dots, u_k\}$.

Applying this to $\{a_{F_j,n}^{-1}\zeta_{F_j}(n) : (j,n) \in \calP\}$ yields the stated scaled binomial ideal and, since the summands $\ZZ^{I_n}$ for distinct $n \in S$ are disjoint, proves~\eqref{eq:multi-trdeg}. Including weight $n = 1$ embeds the weight-$1$ field $A(\{\Reg(F_j)\})$ inside $A(\{D_{1,\rho}\}_{\rho \in I_1})$ and the weight-$\ge 2$ field inside $A(\{D_{n,\rho}\}_{n \in S,\ \rho \in I_n})$ on disjoint sets of algebraically independent indeterminates over $A$, proving linear (and algebraic) disjointness over $A = \Qbar(\pi)$; passing to the directed union over all finite subsets $S \subset \ZZ_{\ge 2}$ extends this linear disjointness to the full field generated by $\{\zeta_{F_j}(n) : 1 \le j \le r,\ n \ge 2\}$ (and identically for $\{\Res_{s=1}\zeta_{F_j}(s)\}$ since $\Res_{s=1}\zeta_{F_j}(s) \in A^\times \cdot \Reg(F_j)$).

\medskip
\emph{(2)} Without loss of generality assume $p$ is even ($s_p = -1$) and $q$ is odd ($s_q = +1$). By Theorem~\ref{thm:wedderburn-factorization}(2),
\[
  Z_{p,q}(F_j) \;=\; (a_{F_j,p}\, a_{F_j,q}) \cdot D^{w_j},
  \qquad
  w_j \;:=\; \Bigl((\dim \rho^{H_j})_{\rho \in I_p},\; (\dim \rho^{H_j})_{\rho \in I_q}\Bigr) \in \ZZ_{\ge 0}^{I_p \sqcup I_q},
\]
where the indeterminates $\{D_{p,\rho}\}_{\rho \in I_p} \sqcup \{D_{q,\rho}\}_{\rho \in I_q}$ are jointly algebraically independent over $\Qbar(\pi)$ by Theorem~\ref{thm:wedderburn-factorization}(1).

\emph{Covering property.} For every $\rho \in \widehat{G}$, the involution $c \in G$ splits $\rho = \rho^{(c = +1)} \oplus \rho^{(c = -1)}$, so by~\eqref{eq:mult-def},
\[
  m_{q,\rho} + m_{p,\rho} \;=\; \dim_{\Qbar} \rho^{(c = +1)} + \dim_{\Qbar} \rho^{(c = -1)} \;=\; \dim_{\Qbar} \rho \;>\; 0.
\]
Hence every irreducible $\rho \in \widehat{G}$ lies in at least one of $I_p$ or $I_q$ (Figure~\ref{fig:wedderburn-parity}, left):
\begin{equation}
\label{eq:covering}
  I_p \cup I_q \;=\; \widehat{G}.
\end{equation}

Therefore $\alpha, \beta \in \ZZ_{\ge 0}^r$ satisfy the monomial collision $\sum_{j=1}^r \alpha_j w_j = \sum_{j=1}^r \beta_j w_j$ in $\ZZ^{I_p \sqcup I_q}$ if and only if $\sum_{j=1}^r \alpha_j \dim \rho^{H_j} = \sum_{j=1}^r \beta_j \dim \rho^{H_j}$ for \emph{every} $\rho \in \widehat{G}$, which by~\eqref{eq:artin-fact} holds if and only if
\begin{equation}
\label{eq:fn-monomial}
  \prod_{j=1}^r \zeta_{F_j}(s)^{\alpha_j} \;=\; \prod_{j=1}^r \zeta_{F_j}(s)^{\beta_j}
\end{equation}
identically on $\RePart(s) > 1$ (and hence on $\CC$). Evaluating~\eqref{eq:fn-monomial} at $s = p$ and $s = q$ and multiplying yields
\begin{equation}
\label{eq:val-monomial}
  \prod_{j=1}^r Z_{p,q}(F_j)^{\alpha_j} \;=\; \prod_{j=1}^r Z_{p,q}(F_j)^{\beta_j}.
\end{equation}
Dividing both sides of~\eqref{eq:val-monomial} by the identical nonzero monomial $D^{\sum \alpha_j w_j} = D^{\sum \beta_j w_j}$ establishes \emph{exact scalar cancellation}:
\begin{equation}
\label{eq:scalar-cancel}
  \prod_{j=1}^r (a_{F_j,p}\, a_{F_j,q})^{\alpha_j}
  \;=\;
  \prod_{j=1}^r (a_{F_j,p}\, a_{F_j,q})^{\beta_j}
  \qquad \text{whenever } \sum_{j=1}^r \alpha_j w_j = \sum_{j=1}^r \beta_j w_j.
\end{equation}

To prove~\eqref{eq:ideal-equality}, let $P(Y_1, \dots, Y_r) = \sum_\alpha \kappa_\alpha Y^\alpha \in \Qbar(\pi)[Y_1, \dots, Y_r]$ vanish at $(Z_{p,q}(F_1), \dots, Z_{p,q}(F_r))$. Substituting $Z_{p,q}(F_j) = (a_{F_j,p} a_{F_j,q}) D^{w_j}$ and grouping by $u = \sum_j \alpha_j w_j \in \ZZ_{\ge 0}^{I_p \sqcup I_q}$, algebraic independence of $\{D_{p,\rho}\} \sqcup \{D_{q,\rho}\}$ over $\Qbar(\pi)$ yields
\[
  \sum_{\alpha \,:\, \sum_j \alpha_j w_j = u} \kappa_\alpha \prod_{j=1}^r (a_{F_j,p}\, a_{F_j,q})^{\alpha_j} \;=\; 0
\]
for every $u$. By~\eqref{eq:scalar-cancel}, $\gamma_u := \prod_j (a_{F_j,p} a_{F_j,q})^{\alpha_j} \in \Qbar(\pi)^\times$ is constant across all $\alpha$ in the $u$-class. Dividing by $\gamma_u \neq 0$ gives $\sum_{\sum \alpha_j w_j = u} \kappa_\alpha = 0$, so choosing one representative $\alpha^{(u)}$ per class writes $P(Y) = \sum_u \sum_\alpha \kappa_\alpha (Y^\alpha - Y^{\alpha^{(u)}})$, where every binomial $Y^\alpha - Y^{\alpha^{(u)}}$ satisfies~\eqref{eq:fn-monomial} and hence belongs to $I_{\Qbar(\pi)}(\zeta_{F_1}(s), \dots, \zeta_{F_r}(s))$. Conversely, by Lemma~\ref{lem:artin-indep} (\eqref{eq:zeta-binomial-ideal}), $I_{\Qbar(\pi)}(\zeta_{F_1}(s), \dots, \zeta_{F_r}(s))$ is generated by the binomials $Y^\alpha - Y^\beta$ satisfying~\eqref{eq:fn-monomial}, and every such binomial vanishes at $(Z_{p,q}(F_1), \dots, Z_{p,q}(F_r))$ by~\eqref{eq:val-monomial}. This proves~\eqref{eq:ideal-equality}.

For~\eqref{eq:two-val-trdeg}, the map $\ZZ^{\widehat{G}} \to \ZZ^{I_p \sqcup I_q}$ repeating coordinates in $I_p \cap I_q$ is injective by~\eqref{eq:covering}, so $\rank_{\QQ}\{w_1, \dots, w_r\} = \rank_{\QQ}\{(\dim \rho^{H_j})_{\rho \in \widehat{G}}\} = \rank_{\QQ}\{\Ind_{H_j}^G \one\}$.

For~(2b), the implications $\text{(i)} \Rightarrow \text{(ii)} \Rightarrow \text{(iii)} \Rightarrow \text{(iv)}$ are immediate. Assume~(iv): $Z_{p,q}(F)$ and $Z_{p,q}(K)$ are algebraically dependent over $\Qbar(\pi)$. By~\eqref{eq:two-val-trdeg} with $r = 2$, $w_F$ and $w_K$ are $\QQ$-linearly dependent, so $\lambda w_F = \mu w_K$ for some $(\lambda, \mu) \in \QQ^2 \setminus \{(0, 0)\}$. Because $q$ is odd ($s_q = +1$), the trivial representation $\one$ belongs to $I_q$ ($m_{q,\one} = \dim \one^{(c = +1)} = 1 > 0$) with $\dim \one^{H_F} = \dim \one^{H_K} = 1$. Comparing the $(q, \one)$-coordinate of $\lambda w_F = \mu w_K$ forces $\lambda = \mu \neq 0$, hence $w_F = w_K$. By~\eqref{eq:covering}, $\dim \rho^{H_F} = \dim \rho^{H_K}$ for all $\rho \in \widehat{G}$, so $\zeta_F(s) \equiv \zeta_K(s)$ by~\eqref{eq:artin-fact}, proving $\text{(iv)} \Rightarrow \text{(i)}$.

For~(2c), if $F$ is totally real then $d_{2k}(F) = 0$ so $\zeta_F(2k) \in \Qbar(\pi)^\times$ by the Siegel--Klingen theorem~\cite{Sie37,Kli62,Sie69}; if $F$ is imaginary quadratic then $\zeta_F(2k+1) = \zeta(2k+1) L(2k+1, \chi_F)$ with $L(2k+1, \chi_F) \in \Qbar(\pi)^\times$ (since $\chi_F(-1) = -1$ makes $s = 2k+1$ critical for $\chi_F$), so $\zeta_F(2k+1)/\zeta_{\QQ}(2k+1) \in \Qbar(\pi)^\times$.

\medskip
\emph{(3)} Take $r = 1$ ($F_1 = F$) and any finite subset $S \subset \{n \ge 2 : d_n(F) > 0\}$. For each $n \in S$, $d_n(F) = \sum_{\rho \in I_n} m_{n,\rho} \dim \rho^{H_F} > 0$, so $(\dim \rho^{H_F})_{\rho \in I_n}$ is nonzero of rank~$1$. Likewise, when $r_1 + r_2 > 1$, $\dim W_1^{H_F} = r_1 + r_2 - 1 > 0$, so $(\dim \rho^{H_F})_{\rho \in I_1}$ is nonzero of rank~$1$. By~(1), the transcendence degree over $\Qbar(\pi)$ equals $|S|$ (respectively $|S| + 1$), giving algebraic independence over $\Qbar(\pi)$ and hence over $\Qbar$ jointly with $\pi$ (since $\pi$ is transcendental).

\medskip
\emph{(4)} For each $\rho \in \widehat{G}$, $m_{n,\rho} = \frac{1}{2}(\chi_\rho(1) + s_n \chi_\rho(c))$ is rational and hence constant on $\Gal(\Qbar/\QQ)$-orbits; thus $I_n$ is a union of complete Galois orbits $\mathcal{O} \subseteq I_n$. Because $\dim \rho^H = |H|^{-1} \sum_{h \in H} \chi_\rho(h)$ is rational, the column $(\dim \rho^H)_{H \le G}$ is constant on each orbit $\mathcal{O}$, bounding the rank above by the number of Galois orbits in $I_n$. Conversely, suppose a linear combination $\psi = \sum_{\mathcal{O} \subseteq I_n} \lambda_{\mathcal{O}} \sum_{\rho \in \mathcal{O}} \chi_\rho$ satisfies $\sum_{h \in H} \psi(h) = 0$ for every cyclic subgroup $H \le G$. Because raising a generator of $H$ to any power coprime to $|H|$ acts on character values by a cyclotomic Galois automorphism, $\psi$ is constant on the set of generators of $H$. Partitioning $H$ into the generator sets of its subgroups and inducting on $|H|$ gives $\psi(g) = 0$ for all $g \in G$; orthogonality of irreducible characters forces $\lambda_{\mathcal{O}} = 0$ for every $\mathcal{O}$. Hence the rank equals the number of Galois orbits in $I_n$, attained already by cyclic $H \le G$.

For $Z_{p,q}(L^H)$, by~\eqref{eq:two-val-trdeg} the transcendence degree equals $\rank_{\QQ}\{\Ind_H^G \one : H \le G\}$. Every permutation character $\Ind_H^G \one$ is constant on generators of conjugate cyclic subgroups; evaluating the permutation characters of representatives $C_i \le G$ for the conjugacy classes of cyclic subgroups on generators $g_j$ of $C_j = \langle g_j \rangle$ (ordered by $|C_i|$) produces a triangular matrix (since $x^{-1} g_j x \in C_i$ implies $x^{-1} C_j x \subseteq C_i$, forcing $|C_j| \le |C_i|$ with equality if and only if $i = j$) with nonzero diagonal entries $[N_G(C_i) : C_i]$, proving that the rank equals the number of conjugacy classes of cyclic subgroups of $G$, attained already by cyclic subgroups of $G$ (matching the rational character dimension in Artin's induction theorem~\cite{Art31}).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:linear-tower}]
\emph{(1)} Keep the notation of Theorem~\ref{thm:main-two-value}(2) with $p$ even and $q$ odd. Each $Z_{p,q}(F_j) = (a_{F_j,p} a_{F_j,q}) D^{w_j}$ has nonzero scalar prefactor $a_{F_j,p} a_{F_j,q} \in \Qbar(\pi)^\times$ and exponent vector $w_j \in \ZZ_{\ge 0}^{I_p \sqcup I_q}$ whose $(q, \one)$-coordinate is $\dim \one^{H_j} = 1 \neq 0$. Because $\zeta_{F_i}(s) \not\equiv \zeta_{F_j}(s)$ for $i \neq j$, the exponent vectors $0, w_1, \dots, w_r$ are pairwise distinct by~\eqref{eq:covering} and~\eqref{eq:artin-fact}. By algebraic independence of $\{D_{p,\rho}\} \sqcup \{D_{q,\rho}\}$ over $\Qbar(\pi)$, distinct monomials $1, D^{w_1}, \dots, D^{w_r}$ are linearly independent over $\Qbar(\pi)$, proving linear independence of $\{1, Z_{p,q}(F_1), \dots, Z_{p,q}(F_r)\}$. When $F_1, \dots, F_r$ are totally real and $q \ge 3$ is odd, taking $p = 2$ gives $\zeta_{F_j}(2) \in \Qbar(\pi)^\times$~\cite{Sie37,Kli62,Sie69}, so rescaling $Z_{2,q}(F_j) = \zeta_{F_j}(2)\zeta_{F_j}(q)$ by $\zeta_{F_j}(2)^{-1} \in \Qbar(\pi)^\times$ preserves linear independence over $\Qbar(\pi)$.

\medskip
\emph{(2)} For two Galois fields $F, K/\QQ$ inside $L = FK$ with $G = \Gal(L/\QQ)$, the normal subgroups $H_F = \Gal(L/F)$ and $H_K = \Gal(L/K)$ equal the kernels of $\Ind_{H_F}^G \one$ and $\Ind_{H_K}^G \one$ respectively, so $\zeta_F(s) \equiv \zeta_K(s) \iff H_F = H_K \iff F = K$, and Theorem~\ref{thm:main-two-value}(2b) gives the two-field equivalence.

For a general ordered family $F_1, \dots, F_r$ satisfying $F_j \not\subseteq N_{j-1}$ for all $1 \le j \le r$, let $L/\QQ$ be the Galois closure of $F_1 \cdots F_r$, $G = \Gal(L/\QQ)$, $H_0 = G$ ($F_0 = \QQ$), $H_j = \Gal(L/F_j)$, and $U_{j-1} = \Gal(L/N_{j-1}) \trianglelefteq G$. Because $F_j \not\subseteq N_{j-1}$, we have $U_{j-1} \not\subseteq H_j$; choose $g_j \in U_{j-1} \setminus H_j$. Since $U_{j-1} \trianglelefteq G$ fixes the Galois closure $N_{j-1} \supseteq F_0 F_1 \cdots F_{j-1}$, $g_j$ fixes every conjugate of $F_i$ ($0 \le i < j$), hence lies in every conjugate of $H_i$ and fixes every coset in $G/H_i$. Thus the permutation character $\theta_i := \Ind_{H_i}^G \one$ satisfies $\theta_i(1) - \theta_i(g_j) = 0$ for all $0 \le i < j$, whereas $g_j \notin H_j$ moves the identity coset $1 \cdot H_j \in G/H_j$, giving $\theta_j(1) - \theta_j(g_j) > 0$. Applying the linear functionals $\lambda_0(\chi) := \chi(1)$ and $\lambda_j(\chi) := \chi(1) - \chi(g_j)$ ($1 \le j \le r$) to $(\theta_0, \theta_1, \dots, \theta_r)$ yields an upper-triangular $(r + 1) \times (r + 1)$ matrix with strictly positive diagonal $(\theta_0(1), \theta_1(1) - \theta_1(g_1), \dots, \theta_r(1) - \theta_r(g_r))$. Hence $\theta_0, \theta_1, \dots, \theta_r$ are $\QQ$-linearly independent, and Theorem~\ref{thm:main-two-value}(2a) (\eqref{eq:two-val-trdeg}) proves that $Z_{p,q}(\QQ), Z_{p,q}(F_1), \dots, Z_{p,q}(F_r)$ are algebraically independent over $\Qbar(\pi)$.
\end{proof}

\section{Worked examples and structural edge cases}
\label{sec:examples}

We first prove Proposition~\ref{prop:a4-sharpness}, showing that the normal-closure separation condition in Corollary~\ref{cor:linear-tower}(2) cannot be relaxed to step-by-step Galois towers, and then record four structural examples illustrating the sharpness of Theorem~\ref{thm:main-two-value}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  x=0.95cm, y=1.0cm,
  font=\footnotesize,
  >=Stealth,
  fbox/.style={draw, rounded corners=2.5pt, minimum width=1.64cm, minimum height=0.56cm, inner sep=2.2pt, align=center, font=\fontsize{6.0}{7.0}\selectfont}
]
\definecolor{okGreenFill}{HTML}{D4EDDC}
\definecolor{okGreenEdge}{HTML}{1E6B3C}
\definecolor{warnRedFill}{HTML}{F7D4D4}
\definecolor{warnRedEdge}{HTML}{9E2A2B}
\definecolor{blueFill}{HTML}{DCE8F5}
\definecolor{blueEdge}{HTML}{1F5C99}

\begin{scope}[xshift=0cm]
  \node[anchor=base, font=\scriptsize\bfseries] at (3.60, 5.96) {\strut (a) Normal-closure separation $F_j \not\subseteq N_{j-1}$ (Cor.\ 1.3(2))};

  \node[fbox, fill=blueFill, draw=blueEdge] (q0) at (1.02, 1.84) {$F_0 = \mathbb{Q}$\\{\tiny $H_0 = G$}};
  \node[fbox, fill=okGreenFill, draw=okGreenEdge] (f1) at (1.02, 3.00) {$F_1 \not\subseteq \mathbb{Q}$\\{\tiny $g_1 \in G \setminus H_1$}};
  \node[fbox, fill=okGreenFill, draw=okGreenEdge] (f2) at (1.02, 4.16) {$F_2 \not\subseteq N_1$\\{\tiny $g_2 \in U_1 \setminus H_2$}};
  \node[fbox, fill=okGreenFill, draw=okGreenEdge] (fr) at (1.02, 5.38) {$F_r \not\subseteq N_{r-1}$\\{\tiny $g_r \in U_{r-1} \setminus H_r$}};

  \draw[->, thick, okGreenEdge] (q0.north) -- (f1.south);
  \draw[->, thick, okGreenEdge] (f1.north) -- (f2.south);
  \draw[dotted, thick, okGreenEdge] (f2.north) -- (fr.south);

  \draw[rounded corners=3pt, draw=okGreenEdge!75, fill=okGreenFill!25, line width=0.75pt] (2.42, 1.54) rectangle (7.20, 5.68);
  \node[anchor=north, font=\fontsize{6.5}{7.5}\selectfont\bfseries, text=okGreenEdge] at (4.81, 5.58) {Upper-Triangular Witness Matrix};
  \node[anchor=north, font=\fontsize{5.6}{6.6}\selectfont, text=black!75] at (4.81, 5.18) {$\lambda_0(\chi) = \chi(1),\;\; \lambda_j(\chi) = \chi(1) - \chi(g_j)$};

  \node[align=center, font=\scriptsize] at (4.81, 3.68) {%
    $\begin{pmatrix}
      1 & * & * & \cdots \\
      0 & {>}0 & * & \cdots \\
      0 & 0 & {>}0 & \cdots \\
      0 & 0 & 0 & {>}0
    \end{pmatrix}$%
  };

  \node[align=center, font=\fontsize{5.6}{6.8}\selectfont, text=black!80] at (4.81, 2.12) {%
    $g_j \in U_{j-1} = \operatorname{Gal}(L/N_{j-1}) \trianglelefteq G$\\
    fixes all $G/H_i$ ($i < j$), moves $1 \cdot H_j$%
  };

  \draw[rounded corners=2.5pt, draw=okGreenEdge, fill=okGreenFill!65, line width=0.8pt] (0.0, 0.00) rectangle (7.20, 1.28);
  \node[align=center, font=\fontsize{5.8}{7.1}\selectfont, text=okGreenEdge!85!black] at (3.60, 0.64) {%
    \textbf{Full Rank $\implies$ Full Algebraic Independence:}\\[1.5pt]
    $\theta_0,\theta_1,\dots,\theta_r$ are $\mathbb{Q}$-linearly independent\\
    $\implies Z_{p,q}(\mathbb{Q}), Z_{p,q}(F_1), \dots, Z_{p,q}(F_r)$ alg.\ indep.\ over $\overline{\mathbb{Q}}(\pi)$%
  };
\end{scope}

\begin{scope}[xshift=7.70cm]
  \node[anchor=base, font=\scriptsize\bfseries] at (3.75, 5.96) {\strut (b) $A_4$ tower counterexample (Prop.\ 1.4)};

  \node[fbox, fill=blueFill, draw=blueEdge, minimum width=2.36cm] (a0) at (1.20, 1.84) {$\mathbb{Q}$ (deg $1$)\\{\tiny $H_0 = A_4$}};
  \node[fbox, fill=blueFill, draw=blueEdge, minimum width=2.36cm] (a1) at (1.20, 3.00) {$F_1 = L^{V_4}$ (deg $3$)\\{\tiny $V_4 \trianglelefteq A_4$ (Galois)}};
  \node[fbox, fill=warnRedFill, draw=warnRedEdge, line width=0.9pt, minimum width=2.36cm] (a2) at (1.20, 4.16) {$F_2 = L^{C_2}$ (deg $6$)\\{\tiny $C_2 \ntrianglelefteq A_4$ (non-Gal.)}};
  \node[fbox, fill=warnRedFill, draw=warnRedEdge, line width=0.9pt, minimum width=2.36cm] (a3) at (1.20, 5.38) {$L = L^{\{1\}}$ (deg $12$)\\{\tiny $L = N_2$ (closure)}};

  \draw[->, thick, blueEdge] (a0.north) -- (a1.south) node[midway, left=2.5pt, font=\tiny] {$3$};
  \draw[->, thick, warnRedEdge] (a1.north) -- (a2.south) node[midway, left=2.5pt, font=\tiny] {$2$};
  \draw[->, thick, warnRedEdge] (a2.north) -- (a3.south) node[midway, left=2.5pt, font=\tiny] {$2$};

  \draw[rounded corners=3pt, draw=warnRedEdge!75, fill=warnRedFill!25, line width=0.75pt] (2.86, 1.54) rectangle (7.50, 5.68);
  \node[anchor=north, align=center, font=\fontsize{6.0}{7.0}\selectfont\bfseries, text=warnRedEdge] at (5.18, 5.58) {Permutation Characters of $A_4$\\[-1pt]{\fontsize{4.9}{5.7}\selectfont\normalfont on $(1,\; V_4{\setminus}\{1\},\; C_3^{+},\; C_3^{-})$ (4 classes)}};

  \node[align=left, font=\fontsize{5.6}{7.8}\selectfont] at (5.18, 3.84) {%
    $\theta_0 = (\phantom{1}1,\; 1,\; 1,\; 1)$ \;\; ($\mathbb{Q}$)\\
    $\theta_1 = (\phantom{1}3,\; 3,\; 0,\; 0)$ \;\; ($F_1$, Galois)\\
    $\theta_2 = (\phantom{1}6,\; 2,\; 0,\; 0)$ \;\; ($F_2$, non-Galois)\\
    $\theta_3 = (12,\; 0,\; 0,\; 0)$ \;\; ($L = N_2$)%
  };

  \node[draw=warnRedEdge, fill=white, rounded corners=2pt, inner xsep=3.5pt, inner ysep=2.2pt, align=center, font=\fontsize{5.7}{6.7}\selectfont, text=warnRedEdge] at (5.18, 2.18) {%
    $L \subseteq N_2$ violates $F_3 \not\subseteq N_2$:\\[1pt]
    $\mathbf{3\theta_2 = 2\theta_1 + \theta_3}$ \; (rank $3 < 4$)%
  };

  \draw[rounded corners=2.5pt, draw=warnRedEdge, fill=warnRedFill!65, line width=0.8pt] (0.0, 0.00) rectangle (7.50, 1.28);
  \node[align=center, font=\fontsize{5.8}{7.1}\selectfont, text=warnRedEdge!90!black] at (3.75, 0.64) {%
    \textbf{Exact Binomial Relation Along Strict Tower:}\\[1.5pt]
    $\zeta_{F_2}(s)^3 = \zeta_{F_1}(s)^2 \zeta_L(s) \implies Z_{p,q}(F_2)^3 = Z_{p,q}(F_1)^2 Z_{p,q}(L)$\\
    {\color{black!75}Step-by-step normality does not suffice without $F_j \not\subseteq N_{j-1}$.}%
  };
\end{scope}

\end{tikzpicture}
\caption{Normal-closure separation in Corollary~\ref{cor:linear-tower}(2) versus the step-by-step normal $A_4$ counterexample in Proposition~\ref{prop:a4-sharpness}. Left: when $F_j \not\subseteq N_{j-1}$ at every step, choosing $g_j \in \Gal(L/N_{j-1}) \setminus H_j$ produces an upper-triangular character-difference matrix with strictly positive diagonal, forcing algebraic independence of $Z_{p,q}(\QQ), Z_{p,q}(F_1), \dots, Z_{p,q}(F_r)$ over $\Qbar(\pi)$. Right: in the step-by-step Galois $A_4$-tower $\QQ \subsetneq F_1 = L^{V_4} \subsetneq F_2 = L^{C_2} \subsetneq L$, the normal closure of $F_2$ already equals $L$, collapsing $3\theta_2 = 2\theta_1 + \theta_3$ and forcing $Z_{p,q}(F_2)^3 = Z_{p,q}(F_1)^2 Z_{p,q}(L)$.}
\label{fig:tower-a4}
\end{figure}

\begin{proof}[Proof of Proposition~\ref{prop:a4-sharpness}]
Let $F_1 := \QQ(\zeta_7 + \zeta_7^{-1})$ be the maximal real subfield of $\QQ(\zeta_7)$, a totally real cyclic cubic extension of $\QQ$ with Galois group $C_3$, and let $u_1, u_2, u_3$ be the three real conjugates of the unit $u := \zeta_7 + \zeta_7^{-1}$ (which is a root of $x^3 + x^2 - 2x - 1 = 0$, so $u_1 u_2 u_3 = 1$). Evaluating $2\cos(2\pi k/7)$ for $k = 1, 2, 3$ gives signs $(+, -, -)$, so the signs of $(u_1, u_2, u_3)$ across the three real embeddings of $F_1$ are the three cyclic permutations of $(+, -, -)$. Since the sign vectors $(+, -, -)$, $(-, +, -)$, $(-, -, +)$ span a $2$-dimensional $\FF_2$-subspace of $\{\pm 1\}^3$, the square classes of $u_1, u_2, u_3$ in $F_1^\times / (F_1^\times)^2$ satisfy $u_1 u_2 u_3 = 1$ and generate a subgroup of rank~$2$.

Set $L := F_1(\sqrt{u_1}, \sqrt{u_2}, \sqrt{u_3})$. By Kummer theory, $\Gal(L/F_1) \cong V_4 = C_2 \times C_2$, and $L/\QQ$ is Galois because $\{u_1, u_2, u_3\}$ is $\Gal(F_1/\QQ)$-stable. By Sylow's theorem (since $\gcd(4, 3) = 1$), an element of order~$3$ supplies a splitting section $C_3 \hookrightarrow G := \Gal(L/\QQ)$, and $\Gal(F_1/\QQ)$ permutes the three quadratic subfields $F_1(\sqrt{u_i})$ of $L/F_1$ transitively, so $G \cong V_4 \rtimes C_3 \cong A_4$.

Choose $C_2 := \Gal(L/F_1(\sqrt{u_1})) < V_4 < A_4$ of order~$2$ and put $F_2 := L^{C_2} = F_1(\sqrt{u_1}) = \QQ(\sqrt{u_1})$, $F_3 := L$ (Figure~\ref{fig:tower-a4}, right). Each step in the strictly nested tower $\QQ \subsetneq F_1 \subsetneq F_2 \subsetneq L$ is Galois ($[F_1:\QQ] = 3$, $[F_2:F_1] = 2$, $[L:F_2] = 2$), yet the normal closure of $F_2$ over $\QQ$ is already $L$ because $C_2$ is not normal in $A_4$ and its core is trivial. Computing the permutation characters $\theta_1 = \Ind_{V_4}^{A_4}\one$, $\theta_2 = \Ind_{C_2}^{A_4}\one$, and $\theta_3 = \Ind_{\{1\}}^{A_4}\one$ on the four conjugacy classes of $A_4$---the identity, the three involutions in $V_4$, and the two classes of $3$-cycles---gives:
\[
  \theta_1 = (3, 3, 0, 0),
  \qquad
  \theta_2 = (6, 2, 0, 0),
  \qquad
  \theta_3 = (12, 0, 0, 0).
\]
Hence $3\theta_2 = (18, 6, 0, 0) = 2\theta_1 + \theta_3$ (the classical $A_4$ Brauer--Kuroda relation; cf.~\cite{BD15} and~\cite[\S2]{BdS13}). By~\eqref{eq:artin-fact}, $\zeta_{F_2}(s)^3 = \zeta_{F_1}(s)^2 \zeta_L(s)$ identically on $\CC$, and evaluating at $s = p$ and $s = q$ yields~\eqref{eq:a4-relation}.
\end{proof}

\begin{example}[Totally real fields ($c = 1$)]
When $L$ is totally real, $c = 1$ acts trivially on every $\rho \in \widehat{G}$. For even $p \ge 2$, $W_p = 0$ and $I_p = \emptyset$, so the product in~\eqref{eq:subfield-zeta} is empty and $\zeta_F(p) = a_{F,p} \in \Qbar(\pi)^\times$~\cite{Sie37,Kli62,Sie69}. For odd $q \ge 3$, $W_q = \QQ[G]$ and $I_q = \widehat{G}$, so $I_p \cup I_q = \widehat{G}$ still holds and the single odd value $\zeta_F(q)$ already captures the full Artin factorization up to $\Qbar(\pi)^\times$ (giving the totally real specialization in Corollary~\ref{cor:linear-tower}(1)).
\end{example}

\begin{example}[Mixed-signature non-Galois cubic {$F = \QQ(\sqrt[3]{2})$}]
Let $F = \QQ(\sqrt[3]{2}) \subset \RR$ and $L = \QQ(\sqrt[3]{2}, \zeta_3)$ ($\zeta_3 = e^{2\pi i/3}$), so $G = \Gal(L/\QQ) \cong S_3$, $H = \Gal(L/F) = \langle c \rangle \cong C_2$ (with $c = (23)$), and $\widehat{S_3} = \{\one, \sgn, V_2\}$. Here $I_2 = \{\sgn, V_2\}$ (since $m_{2,\one} = 0$, $m_{2,\sgn} = 1$, $m_{2,V_2} = 1$) and $I_3 = \{\one, V_2\}$ (since $m_{3,\one} = 1$, $m_{3,\sgn} = 0$, $m_{3,V_2} = 1$). Because $\dim(\one^H, \sgn^H, V_2^H) = (1, 0, 1)$, we match $d_2(F) = 1$, $d_3(F) = 2$, and Theorem~\ref{thm:wedderburn-factorization}(2) gives
\[
  \zeta_F(2) = a_{F,2}\, D_{2,V_2},
  \qquad
  \zeta_F(3) = a_{F,3}\, D_{3,\one}\, D_{3,V_2},
\]
mirroring $\zeta_F(s) = \zeta(s) L(V_2, s)$, while Theorem~\ref{thm:main-two-value}(3) shows that $\{\pi, \Reg(F), \zeta_F(2), \zeta_F(3), \zeta_F(4), \dots\}$ is algebraically independent over $\Qbar$.
\end{example}

\begin{example}[Arithmetically equivalent non-isomorphic degree-$7$ fields~\cite{Per77}]
In Perlis's minimal example with $G = \GL_3(\FF_2)$ ($|G| = 168$), the stabilizer $H_1$ of a nonzero vector in $\FF_2^3$ and the stabilizer $H_2$ of a $2$-dimensional subspace in $\FF_2^3$ are non-conjugate subgroups of index~$7$ with isomorphic permutation representations $\Ind_{H_1}^G \one \cong \Ind_{H_2}^G \one$. Their fixed fields $F_1 = L^{H_1}$ and $F_2 = L^{H_2}$ are non-isomorphic yet satisfy $\zeta_{F_1}(s) \equiv \zeta_{F_2}(s)$ and $Z_{p,q}(F_1) = Z_{p,q}(F_2)$, confirming that $Z_{p,q}(F)$ detects \emph{exact arithmetical equivalence} rather than field isomorphism.
\end{example}

\begin{example}[Role of Lemma~\ref{lem:artin-indep} and the trivial constituent $\one \in I_q$]
Two structural mechanisms make Theorem~\ref{thm:main-two-value}(2) sharp. First, an additive relation $f_1(s) + f_2(s) = f_3(s)$ among analytic functions would not persist after forming products $f_j(p) f_j(q)$; Lemma~\ref{lem:artin-indep} proves via Chebotarev density and Dirichlet-series uniqueness that $I_{\CC}(\zeta_{F_1}(s), \dots, \zeta_{F_r}(s))$ is purely binomial, sealing the converse inclusion in~\eqref{eq:ideal-equality}. Second, because $q$ is odd, $\one \in I_q$ has $\dim \one^H = 1$ for every subgroup $H \le G$; hence any linear dependence $\lambda w_F = \mu w_K$ between two exponent vectors forces $\lambda = \mu \neq 0$ and $w_F = w_K$, upgrading the ratio test ($Z_{p,q}(F)/Z_{p,q}(K)$ algebraic over $\Qbar(\pi)$) all the way to arbitrary algebraic dependence of $Z_{p,q}(F)$ and $Z_{p,q}(K)$ over $\Qbar(\pi)$.
\end{example}

\section{Discussion}
\label{sec:discussion}

Theorem~\ref{thm:main-two-value} and Theorem~\ref{thm:wedderburn-factorization} convert the companion preprint's proof~\cite{Goe26a} of Grothendieck's period conjecture for mixed Tate motives into a complete algebraic dictionary between polynomial relations among integer Dedekind zeta values and Artin character relations among Dedekind zeta functions. Because opposite-parity integers $p, q \ge 2$ together see both complex-conjugation eigenspaces of every irreducible Galois representation ($I_p \cup I_q = \widehat{G}$), the two-value product $Z(F) = \zeta_F(2)\zeta_F(3)$ captures the entire binomial relation ideal of $(\zeta_{F_1}(s), \dots, \zeta_{F_r}(s))$ without loss of information, while Proposition~\ref{prop:a4-sharpness} shows that the normal-closure hypothesis in Corollary~\ref{cor:linear-tower}(2) cannot be relaxed to step-by-step normality (though normal-closure separation is sufficient rather than necessary, as the $S_3$-tower $\QQ \subset \QQ(\sqrt[3]{2}) \subset \QQ(\sqrt[3]{2}, \zeta_3)$ illustrates).

First, Theorem~\ref{thm:main-two-value} is strictly qualitative: it inherits the qualitative nature of the period orbit bound underlying~\cite{Goe26a}, guaranteeing that $Z(F) \neq Z(K)$ whenever $F$ and $K$ are not arithmetically equivalent without producing an explicit formula for the separation. Although Hermite--Minkowski finiteness and interval arithmetic yield a computable positive minimum of $|Z(F) - Z(K)|$ across all non-arithmetically-equivalent pairs of bounded degree $d$ and discriminant $B$, an explicit a priori quantitative bound---and quantitative transcendence measures---remain open:

\begin{question}[Explicit quantitative separation and transcendence measures for $Z(F)$]
\label{q:effective-sep}
Given pairwise non-arithmetically-equivalent number fields $F_1, \dots, F_r$ of degrees at most $d$ and discriminants bounded by $B$, can one establish an explicit a priori quantitative lower bound on $|Z(F_1) - Z(F_2)|$ and on $|P(Z(F_1), \dots, Z(F_r))|$ for a nonzero polynomial $P \in \ZZ[\pi, Y_1, \dots, Y_r]$ of degree $\delta$ and height $h$ outside $I_{\Qbar(\pi)}(\zeta_{F_1}(s), \dots, \zeta_{F_r}(s))$ in terms of $d, B, \delta$, and $h$?
\end{question}

Second, Theorem~\ref{thm:main-two-value}(2c) proves that no single parity suffices for the \emph{ratio} or \emph{algebraic-dependence} criteria over $\Qbar(\pi)$. In fact, even strict \emph{numerical equality} $\zeta_F(n) = \zeta_K(n)$ at a single integer $n \ge 2$ fails to recognize arithmetical equivalence at both $n = 2$ and $n = 3$:

\begin{remark*}[Exact single-value numerical collisions at $n = 2$ and $n = 3$]
Arithmetic coincidences among generalized Bernoulli numbers produce non-arithmetically-equivalent biquadratic pairs of equal discriminant with identical single zeta values at both parities:
\begin{itemize}
\item At $n = 2$: let $F = \QQ(\sqrt{2}, \sqrt{165})$ and $K = \QQ(\sqrt{6}, \sqrt{110})$. Both are totally real biquadratic fields of discriminant $\Delta_F = \Delta_K = 1{,}742{,}400 = 1320^2$, with quadratic subfield discriminants $(8, 165, 1320)$ and $(24, 165, 440)$ respectively. Their generalized Bernoulli numbers $B_{2,\chi}$ are $(2, 176, 4944)$ and $(12, 176, 824)$, sharing the exact product $1{,}740{,}288$; hence $\zeta_F(2) = \zeta_K(2) = \frac{103}{816750}\pi^8$. Yet $\ell = 7$ splits completely in $F$ ($(\frac{8}{7}) = (\frac{165}{7}) = 1$) and does not split completely in $K$ ($(\frac{24}{7}) = -1$), so $\zeta_F(s) \not\equiv \zeta_K(s)$.
\item At $n = 3$: let $F = \QQ(i, \sqrt{-1595})$ and $K = \QQ(\sqrt{-11}, \sqrt{-145})$. Both are totally complex biquadratic fields sharing the real quadratic subfield $\QQ(\sqrt{1595})$ (discriminant $6380$) and discriminant $\Delta_F = \Delta_K = 40{,}704{,}400 = 6380^2$. Their odd quadratic conductors $(-4, -1595)$ and $(-11, -580)$ have identical product $4 \cdot 1595 = 11 \cdot 580 = 6380$, and their generalized Bernoulli values $B_{3,\chi}$ satisfy $\frac{3}{2} \cdot 4{,}551{,}840 = 18 \cdot 379{,}320 = 6{,}827{,}760$; hence $\zeta_F(3) = \zeta_K(3)$. Yet $\ell = 13$ splits completely in $F$ ($(\frac{-4}{13}) = (\frac{-1595}{13}) = 1$) and not in $K$ ($(\frac{-11}{13}) = -1$), so $\zeta_F(s) \not\equiv \zeta_K(s)$.
\end{itemize}
\end{remark*}

\begin{question}[Classification of single-value collisions $\zeta_F(n) = \zeta_K(n)$]
\label{q:single-value}
By Theorem~\ref{thm:main-two-value}(1), any single-value collision $\zeta_F(n) = \zeta_K(n)$ between non-arithmetically-equivalent fields requires matching exponent vectors on $I_n$ and $a_{F,n} = a_{K,n}$. Do such collisions exist for every integer $n \ge 2$ (and in arbitrarily large finite families at fixed $n$), or do higher-weight collisions become sporadic or finite?
\end{question}

Third, Theorem~\ref{thm:wedderburn-factorization} constructs the generic Artin--Borel block determinants $D_{n,\rho}$ directly from the Wedderburn splitting of Borel's regulator over $\Qbar$, bypassing Gross's conjecture~\cite{Gro05} and Beilinson's conjecture with coefficients for Artin motives---neither of which is needed anywhere in this paper. Two substantial cases are already unconditionally known: (i) for a $1$-dimensional primitive Dirichlet character $\chi \in I_n$ of conductor $N$ (descending from $L = \QQ(\zeta_N)$), evaluating $\eta_n$ on the $\chi$-isotypic cyclotomic element $\sum_{a \in (\ZZ/N\ZZ)^\times} \chi^{-1}(a)\sigma_a(\ell_n(\zeta_N))$ produces $\tau(\chi^{-1})L(\chi, n)$ up to an algebraic scalar (the even-weight imaginary-part projection contributing $1/i$) by Beilinson's theorem for abelian fields~\cite[Corollary~9.6]{HW98}, matching $D_{n,\chi}$ with $L(\chi, n)$ up to $\Qbar(\pi)^\times$; and (ii) for any $\Gal(\Qbar/\QQ)$-orbit $\mathcal{O} \subseteq I_n$, rational permutation-character spanning (Theorem~\ref{thm:main-two-value}(4)) together with~\eqref{eq:subfield-zeta} and~\eqref{eq:artin-fact} already identifies the Galois-orbit product $\prod_{\rho \in \mathcal{O}} D_{n,\rho}$ with $\prod_{\rho \in \mathcal{O}} L(\rho, n)$ up to $\Qbar(\pi)^\times$, covering every rational-valued irreducible $\rho \in I_n$ individually. Connecting individual non-rational nonabelian block determinants $D_{n,\rho}$ to Artin $L$-values (and to the $K$-equivalence of Komiya~\cite{Kom26}) motivates a final question:

\begin{question}[Nonabelian Artin $L$-value identification of generic Artin--Borel block determinants]
\label{q:artin-l-values}
For a finite Galois extension $L/\QQ$ with $G = \Gal(L/\QQ)$, an integer $n \ge 2$, and a non-rational nonabelian irreducible representation $\rho \in I_n$, does Gross's / Beilinson's conjecture for Artin motives~\cite{Gro05} identify the individual block determinant $D_{n,\rho}$ of Theorem~\ref{thm:wedderburn-factorization} up to a factor in $\Qbar(\pi)^\times$ with $L(\rho, n)$, thereby transferring Theorem~\ref{thm:wedderburn-factorization}(1) directly to joint algebraic independence of individual non-critical nonabelian Artin $L$-values $\{L(\rho, n) : n \in S,\ \rho \in I_n\}$ over $\Qbar(\pi)$?
\end{question}

\section*{Acknowledgments}

This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result in this paper and assumes full responsibility for its correctness.

\end{document}